\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Uniform Specialization, Monodromy and Discriminants in Towers of Algebraic Curves},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\colorlet{ink}{black}
\colorlet{sea}{black!86}
\colorlet{grayt}{black!72}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}

\begin{document}
\title[Specialization in towers of curves]{Uniform Specialization, Monodromy and Discriminants in Towers of Algebraic Curves}
\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 18, 2026}
\begin{abstract}
Let a fixed finite Galois cover of the projective line over a
number field \(K\) have torus inertia subgroup \(N\), generated by
geometric inertia away from zero and infinity. For any degree bound
there is a single density-one set of exponents \(n\) such that
specialization at \(x^n\) over \(K(x)\) contains \(N\) for every
nontorsion base of bounded degree. We also allow a multiplier in a
fixed finitely generated group, outside its division hull, and prove
an analogous assertion on elliptic curves. Over a larger field the
index loss divides the relative degree. The proof uses low-degree
points on fixed pullbacks and a torsion test for conjugates.
For quadratic covers this describes every bounded-degree point
outside the boundary and torsion fibres as a complete conjugate pair.
For signed trinomials with coprime degrees differing by at least
five, we obtain simultaneous full symmetric groups over the
rationals at every sufficiently high power unconditionally.
Under a stated number-field \(abc\) inequality the assertions hold for
all sufficiently large exponents. On the line the logarithmic root
discriminant of each specialized field, divided by the parameter
height, tends to the total ramification away from zero and infinity
divided by the degree of the cover.
We give a degree criterion for simultaneous radicals of arbitrary
orders and derive a sharp degree threshold for polynomial
perturbations under rational \(abc\). A number-field version
allows the degree gap to shrink. A separate all-degree
height inequality gives full specialization for any finite list
of distinct signed Fermat indices that are odd and sufficiently
large, at nonexceptional abscissas of bounded degree and under
a twist support bound.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
Given a cover of the line, how much of its Galois group survives
above a high power \(x^n\)? For a fixed base \(x\), one can apply
Diophantine finiteness with a fixed set of primes. Here we seek one
set of good exponents that works even if the base is chosen after
the exponent is known. The primes dividing the base can vary freely.

D\`ebes \cite{Debes} investigated reducibility for infinitely many
exponents at a fixed base. Zannier \cite[Theorem 1]{Zan} formulated
a pullback condition for covers of tori. Bary-Soroker, Garzoni and
Matei \cite[Theorem 1.1 and the discussion following it]{BGM}
study density for several fixed bases with independent exponents
under the generalized Riemann hypothesis, and explain why Siegel's
theorem suffices for the one-dimensional fixed-base question.
Our setting is one-dimensional. The quantifier over all bases leads
us to take pullbacks by fixed power maps, apply finiteness on each
pullback, and count multiples of the chosen powers. We also determine
which subgroup must survive when the pullback condition fails.
For varying fields we use the finiteness of low-degree points
that generate the same field as their images. This is a special
case of results of Song and Tucker, and follows also from Derickx
\cite[Corollary~1.2 and Theorem~2.1]{Der}. We include the argument
in our range. The remaining arithmetic issue is that an intermediate
power can lose the field generated by the original base. A bounded
set of torsion orders controls this loss. The proof works for both
the multiplicative group and an elliptic curve, even allowing
translations by a fixed finitely generated subgroup.

A second question concerns the fields separately. The discriminant
of the finite flat algebra gives an upper bound for a weighted
average of their logarithmic root discriminants. A pointwise lower
bound can be obtained from the method of Elkies \cite{Elkies}
and van Frankenhuysen \cite{vF}. We match the two slopes after
removing the contributions of zero and infinity. This explains why
the answer depends only on the ramification on the open torus,
even in a split fibre. For a varying system of radical equations
we give a different proof that permits unbounded field degrees and
accounts for wild ramification.

We separate the unconditional arguments from the height inputs.
We use the effective rational statement of OpenAI \cite{OAI}
and two statements of Alp\"oge, Anonymous and Claude
\cite{AAC} as explicit hypotheses. The report of Sutherland
\cite{MIT} concerns the formal targets of the latter project.
No correctness assertion about the present deductions follows from
that report. For a related explicit form of the radical argument
see \cite{CF}. The logarithmic inequality used here is proved from
the stated hypothesis to make its dependence on degree transparent.

Sections~\ref{sec:ppsharp}--\ref{sec:fldrad} treat the moving
families and develop the height estimates. Section~\ref{sec:nonab}
proves the group and discriminant results and gives examples with
symmetric group. Section~\ref{sec:fermat} returns to the auxiliary
curves for Fermat exponents divisible by three. The claims there about small
indices have separate hypotheses. Section~\ref{sec:tri} treats the
signed trinomials by an independent argument.

\section{Preliminaries and notation}
A curve equipped with radical equations will mean the smooth
projective normalization, component by component, of the finite
algebra over the function field of its base. A fibre algebra at an
unramified value is a product of finite separable extensions of
the residue field. We call the degrees of its factors the residue
degrees. Fields have characteristic zero. For a number field \(L\)
we use the following conventions.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\\midrule
\(h\) & absolute logarithmic Weil height with maximum norms\\
\(\nu_v\), \(\lambda_v\) & integral valuation and \(\log |\mathcal O_L/v|/[L:\mathbb Q]\) at a finite prime \(v\)\\
\(\sigma_L(t)\) & \(\sum_{\nu_v(t)\ne0}\lambda_v\) for \(t\in L^\times\)\\
\(\delta_L\) & \(\log|\operatorname{disc}(L)|/[L:\mathbb Q]\)\\
\(\mu(L)\) & group of roots of unity in \(L\)\\
\(T_m(D)\) & \(\prod_{q:\,m\nmid \nu_q(D)}q\) for \(D\in\mathbb Q^\times\), over rational primes\\
\bottomrule
\end{tabular}
\end{center}
The height of \([a:b]\) is the mean over complex embeddings of
\(\log\max(|a|,|b|)\), with the embeddings understood, minus
\(\sum_v\min(\nu_v(a),\nu_v(b))\lambda_v\). The product formula
gives independence of the coordinates and invariance under field
extension. In particular \(h(a/b)=\log\max(|a|,b)\) for coprime
rational integers with \(b>0\). On a smooth curve a local
parameter is a generator of the maximal ideal in the local ring.
We use the usual Riemann--Hurwitz and Riemann--Roch formulas
\cite[Ch.~IV, \S\S1--2]{Hart}. Local ramification and discriminants
are taken with integral valuations \cite[Chs.~I and III]{Serre}.

\section{Main results}\label{sec:main}
Our first two theorems use a single set of exponents for all base
points over a fixed field. In particular the exceptional exponents
cannot be chosen anew for each base point. The other theorems use
three height hypotheses, distinguished below by their fields of
validity and by the dependence of their constants on the degree.

\subsection{A common set of exponents}
Let \(Y\to\mathbb P^1_K\) be a connected finite Galois cover with
arithmetic group \(G\), where \(K\) is a number field. At a
nonbranch point \(t\in L^\times\) with \(L/K\) finite, let
\(G_{t,L}\le G\) be the specialized group, defined up to conjugacy
by the action of the absolute Galois group of \(L\) on the fibre.
Write \(N\triangleleft G\) for the normal subgroup generated by
geometric inertia above \(\mathbb G_m=\mathbb P^1\setminus\{0,\infty\}\).

Allow also a connected finite Galois cover of an elliptic curve
\(E/K\), defining \(N\) by all its geometric inertia. Use \(B=\mathbb G_m\)
or \(B=E\), with the corresponding group law, written additively
in the common statement. For a finitely generated subgroup
\(\Gamma\subset B(K)\), define its division hull by
\[
 \Gamma^{\rm div}=\{x\in B(\bar K):[a]x\in\Gamma
                      \text{ for some integer }a\ge1\}.
\]
On the multiplicative group \([n]x+\gamma\) denotes \(\gamma x^n\).

\begin{mainresult}[Uniform specialization]\label{main:uniform}
For each integer \(D\ge1\) and each \(\Gamma\) as above there are sets
\(\mathcal B_D\subseteq\mathcal A_D\) of positive integers with
\[
 \operatorname{dens}(\mathcal B_D)=\operatorname{dens}(\mathcal A_D)=1,
 \qquad \#(k\mathbb Z_{>0}\setminus\mathcal A_D)<\infty
 \quad\text{for every sufficiently large fixed }k.
\]
For every \([L:K]\le D\), \(x\in B(L)\setminus\Gamma^{\rm div}\),
\(\gamma\in\Gamma\), put \(t=[n]x+\gamma\). For \(n\in\mathcal A_D\)
this is a nonbranch value. The specialization satisfies
\[
 \begin{aligned}
 n\in\mathcal A_D&\quad\Longrightarrow\quad
       [N:N\cap G_{t,L}]\mid [L:K],\\
 n\in\mathcal B_D&\quad\Longrightarrow\quad
       N\subseteq G_{t,K(x)},\qquad
       [N:N\cap G_{t,L}]\mid[L:K(x)].
 \end{aligned}
\]
For \(D=1\) one may take \(\mathcal B_1=\mathcal A_1\).
Under the field inequality \eqref{eq:fldabc} both conclusions hold
for all sufficiently large \(n\). On the torus for \(K=L=\mathbb Q\)
the rational inequality \eqref{eq:p3} suffices.
\end{mainresult}

Theorem~\ref{thm:abelloss} sharpens the first divisibility for
\(L=K(x)\) on large multiples of a fixed suitable \(k\). Only
an abelian quotient can be lost, cyclic on the torus and generated
by at most two elements on the elliptic curve.
Proposition~\ref{prop:expbound} converts the field inequality
into an effective exponent bound.

The unconditional proof is Theorem~\ref{thm:density}.
The height argument for all large exponents is completed in
Proposition~\ref{prop:ell}. Corollary~\ref{cor:smooth} treats
the thin sequence of exponents supported on a fixed finite set of primes.
For trivial \(\Gamma\) the excluded points are precisely torsion.
There is a genuine restriction for a general \(\Gamma\). If
\([a]x\in\Gamma\), then for every multiple \(n\) of \(a\) an appropriate
translation can make \(t\) the identity, even if that value is branched.

\subsection{Hyperelliptic families of unbounded genus}
The subgroup in Theorem~\ref{main:uniform} has a direct meaning for
quadratic covers. An odd order zero or pole on the open torus forces
the whole group to survive. The following statement also specifies
what must be tested on the exceptional fibres.

\begin{mainresult}[Rational points on quadratic pullbacks]\label{main:hyp}
Let \(f\in K(T)^\times\) have \(r>0\) geometric zeros or poles
of odd order in \(\mathbb G_m\). Let \(C_n\) be the smooth projective
model of \(y^2=f(x^n)\), with projection \(\pi_n=x\), and let
\(\epsilon_j\in\{0,1\}\) be the parity of
\(\operatorname{ord}_j f\) for \(j=0,\infty\). Then
\[
 2g(C_n)=nr+(n\bmod 2)(\epsilon_0+\epsilon_\infty)-2.
\]
For \(n\) in a density-one set that misses only finitely many
multiples of each sufficiently large fixed \(k\), one has
\[
 C_n(K)=
 \coprod_{a\in\{0,\infty\}\cup\mu(K)}
           \pi_n^{-1}(a)(K),\qquad
 \#C_n(K)\le 2|\mu(K)|+4.
\]
On this set the cardinality depends only on \(n\bmod|\mu(K)|\).
Moreover, given \(D\ge1\), for all \(n\) in a common density-one set
every geometric point \(P\) of degree at most \(D\) with nontorsion
\(a=\pi_n(P)\in\bar K^\times\) satisfies
\[
 [K(P):K(a)]=2,\qquad [K(P):K]=2[K(a):K].
\]
Thus all such closed points are complete quadratic fibres.
The rational-point description holds for every sufficiently large
exponent if \(g(C_1)\ge2\). Under \eqref{eq:fldabc} all conclusions
hold for every sufficiently large exponent, for any \(g(C_1)\).
For \(D=1\) and \(K=\mathbb Q\) the latter condition may be replaced
by \eqref{eq:p3}.
\end{mainresult}

The proof in Section~\ref{sec:hypapp} gives the exact residue test
for every term of the disjoint union, including when \(a\) is
a multiple zero or a pole in the affine presentation. The assertion
for \(g(C_1)\ge2\) uses finiteness on a fixed curve. It is
ineffective in general. A fixed finite list of functions, including
any prescribed finite set of twists, can be treated simultaneously
by intersecting the good sets.

\subsection{Discriminants of individual fields}
In the next statement the source need not be Galois. Different
points in the same fibre can have different residue degrees.

\begin{mainresult}[Individual discriminant law]\label{main:disc}
Assume \eqref{eq:fldabc}. Let \(\pi:C\to\mathbb P^1_K\) be a
fixed finite cover of degree \(d\) with \(C\) smooth, projective
and geometrically integral. Define the geometric ramification sum
\[
 b_*=\sum_{Q\in C(\bar K),\ \pi(Q)\in\mathbb G_m}(e_Q(\pi)-1).
\]
Let \(t\in L^\times\) vary in extensions \(L/K\) of bounded degree
with \(h(t)\to\infty\) and \(\sigma_L(t)+\delta_L=o(h(t))\).
If \(\prod_i F_i\) is the fibre algebra over \(L\), then
\[
 \max_i\left|
 \frac{\log|\operatorname{disc}(F_i)|}{[F_i:\mathbb Q]h(t)}
       -\frac{b_*}{d}\right|\longrightarrow 0.
\]
In particular this holds at \(t=\gamma x^n\) over \(L=K(x)\) of
bounded degree for \(\gamma\in\Gamma\subset K^\times\) and
\(x\in\bar K^\times\setminus\Gamma^{\rm div}\) as in
Theorem~\ref{main:uniform}, uniformly as \(n\to\infty\).
\end{mainresult}

Theorem~\ref{thm:disc} identifies the sum \(b_*\) with the degree
of a logarithmic canonical divisor. Its proof supplies a lower
bound for every field and an upper bound for their weighted mean.
Theorem~\ref{thm:raddisc} gives a different discriminant formula
when the number and the degrees of radical equations vary.

\subsection{Radicals of arbitrary order}
For odd \(n\ge11\), let \(\zeta_n=\exp(2\pi i/n)\) and, for a
sign \(\sigma\in\{1,-1\}\), set
\[
 f_{n,\sigma}(X)=
 \prod_{j=1}^{(n-1)/2}
 \left(X+\frac{3}{2+\sigma(\zeta_n^j+\zeta_n^{-j})}\right).
\]
The earlier letters \(K,L\) now specialize to the fields generated
by an abscissa and its trace parameter.

\begin{mainresult}[Full degree with growing lists]\label{main:ferm}
Assume the uniform all-degree inequality \eqref{eq:feruniform}.
Fix \(D\ge1\) and \(0<\varepsilon<1\). Let \(X\ne0\) be algebraic,
\(u+u^{-1}=2+3/X\), \(K=\mathbb Q(X)\), \(L=\mathbb Q(u)\).
Suppose \([K:\mathbb Q]\le D\) and \(u\notin\mu(L)\). Take a
finite list of distinct signed odd indices \((n_i,\sigma_i)\),
integers \(N_i\ge2\) and twists \(A_i\in K^\times\). If
\[
 \sum_{\substack{v\text{ finite in } L\\
   \exists j:\ n_j\le n_i,\ N_j\nmid\nu_v(A_j)}}\lambda_v
 \le (1-\varepsilon)\varphi(n_i)h(u)\qquad\text{for every }i ,
\]
then for \(\min_i n_i\) sufficiently large in terms of \(D,\varepsilon\),
the algebra
\[
 K[Y_1,\ldots,Y_s]\big/
 \big(Y_i^{N_i}-A_i f_{n_i,\sigma_i}(X):1\le i\le s\big)
 \quad\text{is a field of degree }\ \prod_{i=1}^s N_i .
\]
\end{mainresult}

Here \(\varphi\) is Euler's totient. Theorem~\ref{thm:ferall}
proves the assertion. Theorem~\ref{thm:3p} gives an alternative
using \eqref{eq:fldabc} and a separation condition on indices of
the same sign. Both arguments allow arbitrary \(s\).
Corollary~\ref{cor:growing} allows growing fields under a separate
uniform prime estimate after a specified change in the twist test.

\subsection{A sharp bound for moving polynomial terms}
For a polynomial \(P\) put \(\|P\|_1=\sum_j |[X^j]P|\).
In this rational application the coefficients and radical orders
all vary, even with the base point fixed.

\begin{mainresult}[Degree threshold]\label{main:sharp}
Assume \eqref{eq:p3}. For positive integers \(n\) let
\(D_n\in\mathbb Q^\times\), \(m_n\ge2\) integral and
\(0\ne P_n\in\mathbb Z[X]\) of degree \(k_n<n\). Suppose
\[
 \liminf_{n\to\infty}
 \left(1-\frac1{m_n}-\frac{k_n}{n}\right)>0,\qquad
 \log\big(\|P_n\|_1T_{m_n}(D_n)\big)=o(n).
\]
On the normalization of \(D_n y^{m_n}=x^n+P_n(x)\), for all
sufficiently large \(n\), every rational point has
\[
 x\in\{0,1,-1,\infty\}\cup\{a\in\mathbb Q:P_n(a)=0\}.
\]
The strict positive gap cannot be replaced by equality at
\(k_n/n=1-1/m_n\), even for fixed radical order and bounded
coefficient norm.
\end{mainresult}

Theorem~\ref{thm:ppsharp} proves the bound and constructs the
boundary example. Lemma~\ref{lem:local} computes the rational
branches over the remaining values, including infinity.
Under \eqref{eq:fldabc}, Proposition~\ref{prop:movinggap} allows
algebraic coefficients and a positive gap tending to zero at a
controlled rate. Its proof counts poles at unit arguments separately
from poles forced by the growing monomial.

\subsection{An unconditional family with symmetric groups}
A different argument treats high powers in a class of trinomials.
It combines a calculation of the genera of the relevant quotient
curves with Fermat's last theorem.

\begin{mainresult}[Simultaneous signed trinomials]\label{main:tri}
Fix a finite list of integers \(d_i>e_i\ge1\) with
\(\gcd(d_i,e_i)=1\), \(r_i=d_i-e_i\ge5\) and signs
\(\epsilon_i,\eta_i\in\{\pm1\}\). For repeated pairs
\((d_i,e_i)\) require distinct values of
\(\eta_i^{r_i}\epsilon_i^{d_i}\). Put
\[
                F_i(Z,t)=Z^{d_i}-\epsilon_iZ^{e_i}-\eta_i t .
\]
For any fixed number field \(K\), for every sufficiently large
integer \(n\) and every nontorsion \(x\in K^\times\),
\[
 \operatorname{Gal}\left(\prod_i F_i(Z,x^n)\bigg/K\right)
     =\prod_i S_{d_i}
 \quad\Longleftrightarrow\quad
 \text{no }F_i(Z,x^n)\text{ has a root in }K .
\]
Over \(\mathbb Q\) the full product always occurs in this range.
No height inequality is assumed.
\end{mainresult}

The group on the left acts on the separate root sets.
Section~\ref{sec:tri} also describes every rational point of the
normalized individual pullback once \(n/\gcd(n,d_ie_i)\ge3\).
This numerical condition suffices for the point calculation.
The threshold in the group assertion depends on Faltings's theorem.

\section{Proof strategy and dependencies}
Each arrow leads from an input to a step that uses it. Black dashed
boxes record hypotheses, blue dashed boxes record references
and heavy outlines identify main conclusions. Thin solid boxes
give intermediate steps.
Distinct paths to a conclusion record alternative hypotheses.

\tikzset{
  mathstep/.style={draw=ink!75,rounded corners=2pt,fill=ink!3,
     align=center,text width=4.42cm,inner xsep=2pt,inner ysep=4pt,
     minimum height=10.8mm,font=\small},
  source/.style={mathstep,draw=citeblue,dashed,fill=citeblue!4},
  principal/.style={mathstep,draw=ink,line width=.9pt,fill=black!7},
  assumption/.style={mathstep,draw=ink,dashed,fill=white},
  uses/.style={-{Stealth[length=2.0mm,width=1.45mm]},draw=ink!88,
     line width=.55pt,shorten >=1.5pt,shorten <=1.5pt}}
\subsection{Power pullbacks and monodromy}
For the density assertion, Faltings's finiteness theorem applies to
individual components over a fixed field. In bounded degree we use
the argument of Frey and Derickx, based on Mordell--Lang and
the degrees of functions with prescribed poles. The height
minimum in both arguments is Northcott's theorem \cite{Northcott}.
\begin{center}
\begin{tikzpicture}[x=5.22cm,y=-1.58cm]
\node[source] (F) at (0,0) {Faltings \cite{Faltings,ML}\\Frey, Derickx \cite{Frey,Der}};
\node[principal] (A) at (1,0) {Power pullbacks\\Theorems~\ref{thm:density}, \ref{main:uniform}};
\node[mathstep] (S) at (2,0) {Fixed prime support\\Corollary~\ref{cor:smooth}};
\node[mathstep] (L) at (0,1) {Local branches\\Lemma~\ref{lem:local}};
\node[principal] (B) at (1,1) {Quadratic covers\\Theorem~\ref{main:hyp}};
\node[mathstep] (D) at (2,1) {Symmetric groups\\Corollary~\ref{cor:Sn}};
\draw[uses] (F)--(A); \draw[uses] (A)--(S);
\draw[uses] (A)--(B); \draw[uses] (A)--(D);
\draw[uses] (L)--(B); \draw[uses] (L)--(A);
\end{tikzpicture}
\end{center}
A stronger estimate on the source treats every large exponent.
It also bounds each residue field from below. The upper bound
comes from a trace pairing. On elliptic bases the fixed-field part
of Proposition~\ref{prop:ell} uses canonical heights
\cite[Ch.~VIII]{Silverman} independently of this estimate.
\begin{center}
\begin{tikzpicture}[x=5.22cm,y=-1.64cm]
\node[assumption] (F) at (0,0) {Field inequality\\\eqref{eq:fldabc}};
\node[mathstep] (L) at (1,0) {Source height\\Lemma~\ref{lem:logbound}};
\node[source] (R) at (2,0) {Belyi maps \cite{KH}\\Riemann--Roch \cite{Hart}};
\node[mathstep] (M) at (0,1) {Group containment\\Theorem~\ref{thm:mono}};
\node[principal] (D) at (1,1) {Individual fields\\Theorems~\ref{thm:disc} and~\ref{main:disc}};
\node[mathstep] (W) at (2,1) {Different estimate\\proof of \ref{thm:raddisc}};
\node[principal] (A) at (0,2) {All large powers\\\ref{prop:ell}, \ref{main:uniform} and~\ref{main:hyp}};
\node[mathstep] (S) at (1,2) {Symmetric groups\\Corollary~\ref{cor:Sn}};
\draw[uses] (F)--(L); \draw[uses] (R)--(L);
\draw[uses] (L)--(M); \draw[uses] (L)--(D); \draw[uses] (W)--(D);
\draw[uses] (M)--(A); \draw[uses] (M)--(S); \draw[uses] (D)--(S);
\end{tikzpicture}
\end{center}

\subsection{Moving equations and simultaneous radicals}
Over the rationals one primitive triple gives a sharp bound on
the moving degree. The local calculation in Lemma~\ref{lem:local}
then distinguishes the branches that remain.
\begin{center}
\begin{tikzpicture}[x=5.22cm,y=-1.61cm]
\node[assumption] (F) at (0,0) {Rational inequality\\\eqref{eq:p3}};
\node[principal] (L) at (1,0) {Sharp bound\\Theorems~\ref{thm:ppsharp} and~\ref{main:sharp}};
\node[mathstep] (R) at (2,0) {Separated powers\\Theorem~\ref{thm:ppsim}};
\node[mathstep] (M) at (0,1) {Fixed base curve\\Proposition~\ref{prop:base}};
\node[mathstep] (D) at (1,1) {Constant term\\Corollary~\ref{cor:const}};
\draw[uses] (F)--(L); \draw[uses] (L)--(R);
\draw[uses] (F)--(M); \draw[uses] (M)--(D);
\end{tikzpicture}
\end{center}
Over number fields the marked line gives two bounds. Contacts
with the branch divisor constrain small degrees. Primes of
multiplicity one control simultaneous radical extensions.
\begin{center}
\begin{tikzpicture}[x=5.22cm,y=-1.64cm]
\node[mathstep] (L) at (0,0) {Contact weights\\Theorem~\ref{thm:fldheight}};
\node[assumption] (F) at (1,0) {Field inequality\\\eqref{eq:fldabc}};
\node[mathstep] (R) at (2,0) {Simple zeros\\Lemma~\ref{lem:fldone}};
\node[mathstep] (M) at (0,1) {Small degrees\\Corollary~\ref{cor:fldsmall}};
\node[mathstep] (A) at (1,1) {Exponent matrix\\Theorem~\ref{thm:fldrad}};
\node[mathstep] (D) at (2,1) {Wild differents\\Theorem~\ref{thm:raddisc}};
\node[mathstep] (P) at (0.5,2) {Power threshold\\Corollary~\ref{cor:fldpower}};
\node[mathstep] (G) at (1,-1) {Moving gap\\Proposition~\ref{prop:movinggap}};
\draw[uses] (F)--(G);
\draw[uses] (F)--(L); \draw[uses] (F)--(R);
\draw[uses] (L)--(M); \draw[uses] (R)--(A); \draw[uses] (R)--(D);
\draw[uses] (A)--(D); \draw[uses] (M)--(P); \draw[uses] (A)--(P);
\end{tikzpicture}
\end{center}

\subsection{Arithmetic inputs for the Fermat fibres}
The fixed-point calculation in Proposition~\ref{prop:fergon} is
geometric. For the degree of an arithmetic fibre, the first two
routes use the same triangular valuation argument. Only the second
route needs a height estimate in growing fields. The third requires
explicit primes of odd valuation and applies to powers of two.
The last row records a separate input for growing fields.
\begin{center}
\begin{tikzpicture}[x=5.22cm,y=-1.64cm]
\node[assumption] (F) at (0,0) {Fixed-degree bound\\\eqref{eq:fldabc}};
\node[assumption] (U) at (1,0) {All-degree bound\\\eqref{eq:feruniform}};
\node[assumption] (P) at (2,0) {Odd valuations\\as in \cite{F3}};
\node[mathstep] (L) at (0,1) {Simple primes\\Lemma~\ref{lem:fldone}};
\node[mathstep] (A) at (1,1) {Cyclotomic splitting\\proof of \ref{thm:ferall}};
\node[mathstep] (D) at (2,1) {Two-power degrees\\Corollary~\ref{cor:ferwitness}};
\node[mathstep] (R) at (0,2) {Separated indices\\Theorem~\ref{thm:3p}};
\node[principal] (B) at (1,2) {All odd indices\\Theorems~\ref{thm:ferall} and~\ref{main:ferm}};
\node[mathstep] (T) at (2,2) {Triangular step\\proof of \ref{thm:3p}};
\draw[uses] (F)--(L); \draw[uses] (L)--(R);
\draw[uses] (U)--(A); \draw[uses] (A)--(B);
\node[assumption] (V) at (0,3) {Branch estimate\\\eqref{eq:growing} from \cite{RIII}};
\node[mathstep] (G) at (1,3) {Growing fields\\Corollary~\ref{cor:growing}};
\node[source] (H) at (2,3) {Height minimum\\Dobrowolski \cite{Dob}};
\draw[uses] (P)--(D); \draw[uses] (T)--(B);
\draw[uses] (V)--(G); \draw[uses] (H)--(G); \draw[uses] (T)--(G);
\end{tikzpicture}
\end{center}

\subsection{Signed trinomials}
The root obstruction is removed only in the rational case in
the unconditional argument. The genus calculation controls every
other proper specialization through a finite set of parameters.
\begin{center}
\begin{tikzpicture}[x=5.22cm,y=-1.61cm]
\node[source] (T) at (0,0) {Fermat's last theorem\\\cite{Ribet,Wiles,TW}};
\node[mathstep] (R) at (0,1) {Rational points\\Proposition~\ref{prop:triroot}};
\node[mathstep] (G) at (1,0) {Quotient genera\\Lemma~\ref{lem:trigenus}};
\node[source] (F) at (2,0) {Finiteness of points\\\cite{Faltings}};
\node[mathstep] (Q) at (2,1) {Root criterion over \(K\)\\Section~\ref{sec:tri}};
\node[principal] (A) at (1,1) {Full product over \(\mathbb Q\)\\Theorem~\ref{main:tri}};
\draw[uses] (T)--(R); \draw[uses] (R)--(A);
\draw[uses] (F)--(Q); \draw[uses] (G)--(Q); \draw[uses] (Q)--(A);
\end{tikzpicture}
\end{center}

\section{Moving coefficients and a sharp degree threshold}
\label{sec:ppsharp}

The rational argument uses a local test at the exceptional values
and a global bound for every other value. We give the test first,
since singular affine equations may lose or identify branches.

\begin{lemma}\label{lem:local}
Let \(k\) be a field of characteristic zero, \(m\ge2\) an integer and
\(f\) a nonzero rational function on a smooth curve over \(k\).
At a \(k\)-point \(P\) write \(f=t^\nu u(t)\) in a local parameter
\(t\), with \(u(0)\ne0\). The \(k\)-points over \(P\) on the
normalization of \(y^m=f\) correspond bijectively to
\begin{equation}\label{eq:p1}
 z^e=u(0),\qquad z\in k,\qquad e=\gcd(m,\nu).
\end{equation}
\end{lemma}
\begin{proof}
Set \(m'=m/e\), \(a=\nu/e\), so \(\gcd(m',a)=1\), also when
\(\nu=0\) and \(m'=1\). Over \(k((t))\) adjoin \(Z=y^{m'}t^{-a}\).
The two equations \(Z^e=u(t)\), \(y^{m'}=t^a Z\) recover the
original algebra by eliminating \(Z\). The first equation defines
a finite \'etale algebra over \(k[[t]]\), since \(eZ^{e-1}\) is
a unit. Hensel lifting gives one unramified factor for each
irreducible factor of \(Z^e-u(0)\), with that residue field.
Above each such factor, the valuation normalized by \(v(t)=1\)
gives \(v(y)=a/m'\). Its denominator forces ramification index
divisible by \(m'\). Since the equation has degree \(m'\), the
extension is a field, totally ramified, and leaves the residue field
unchanged. The branches are therefore rational exactly for the
linear factors. Changing the parameter scales \(u(0)\) by an
\(e\)-th power, so the count is intrinsic.
\end{proof}

Here we assume the rational \(abc\) inequality as stated in
\cite[main theorem]{OAI}.
For a primitive triple of nonzero integers with one the sum of
the others let \(W\) be their maximum absolute value and
\(R\) the product of primes in their support. Writing
\(\delta=\epsilon/(1+\epsilon)\) for \(\epsilon>0\), we use
\begin{equation}\label{eq:p3}
 \log(W/R)\le\max\{\log C_\epsilon,\delta\log W\}.
\end{equation}
One can reorder and change signs to obtain a sum of positive
terms with the largest term on the right, preserving both \(R\)
and \(W\). The stated estimate is \(W\le\max(C_\epsilon,R^{1+\epsilon})\)
with \(C_\epsilon=\operatorname{tow}_6(10^{15}(1+\lceil1/\epsilon\rceil))\),
\(\operatorname{tow}_0(t)=t\), \(\operatorname{tow}_{i+1}(t)=2^{\operatorname{tow}_i(t)}\).
Only a finite constant for each \(\epsilon\) is needed for
qualitative assertions. The sum norm below permits sparse
polynomials with a growing degree and a bounded number of terms.

\begin{theorem}\label{thm:ppsharp}
Under \eqref{eq:p3}, consider the curves
\[
                D_n y^{m_n}=x^n+P_n(x),
\]
with \(m_n\ge2,\ D_n\in\mathbb Q^\times\),
\(P_n\in\mathbb Z[X]\setminus\{0\}\) of degree \(k_n<n\).
Assume
\[
 \liminf_{n\to\infty}(1-1/m_n-k_n/n)>0,\qquad
 \log\bigl(\|P_n\|_1 T_{m_n}(D_n)\bigr)=o(n),
\]
where the norm is the sum of absolute coefficients.
For all sufficiently large indices the rational points are exactly
the fibres selected by \eqref{eq:p1} above \(0,\pm1,\infty\) and the
rational roots of \(P_n\). The cutoff is effective given effective
rates in the two hypotheses. For each fixed \(m\) the degree
threshold \(1-1/m\) is sharp even for monic squarefree right
sides and bounded coefficient norm.
\end{theorem}
\begin{proof}
Drop subscripts. Write \(x=a/b\) in lowest terms, \(b>0\),
\(H=\max(|a|,b)\), \(h=\log H\), \(M=\|P\|_1\),
\(G=b^kP(a/b)\), \(L=a^n+b^{n-k}G\).
Outside the listed fibres \(H\ge2,\ aG\ne0\).
If \(L=0\), then \(b=1\) by coprimality, so \(H^{n-k}\le M\),
impossible eventually. Otherwise \(L\) is coprime to \(b\).
Every prime dividing \(L\) outside \(T_m(D)\) has valuation in
\(L\) divisible by \(m\), since \(L=D b^n y^m\).

Divide the triple by \(g=\gcd(a^n,G)\), giving
\[
 R\le H^2 \frac{|G|}{g} T_m(D)|L|^{1/m},\qquad
 W\le (1+M)H^n .
\]
Indeed the first term uses only primes of \(a\), the second
uses those of \(bG/g\), and the last uses primes of \(L\).
If \(H=b\) the second term gives \(W\ge H^{n-k}|G|/g\).
If \(H=|a|\) the first gives \(W\ge H^n/g\) and
\(|G|\le MH^k\). Thus in both cases \eqref{eq:p3} yields
\begin{equation}\label{eq:p4}
 \begin{aligned}
 (n(1-1/m)-k-2)h
 &\le\log M+\tfrac1m\log(1+M)+\log T_m(D)\\
 &\quad+\max\{\log C_\epsilon,\delta(nh+\log(1+M))\}.
 \end{aligned}
\end{equation}
More explicitly, in either case
\(R/W\le M T_m(D)(1+M)^{1/m} H^{2+k+n/m-n}\):
for \(H=b\) the factor \(|G|/g\) cancels, and for \(H=|a|\)
the denominator \(g\) cancels before using \(|G|\le MH^k\).
Choose \(\delta\) strictly below the positive lower limit and
divide by \(nh\). The right side has upper limit at most
\(\delta\), a contradiction. The cancellation of \(g\) is
essential to the threshold in \eqref{eq:p4}.

At the boundary take \(n=mr\) with \(m\) fixed and
\[
         x^n+P_n(x)=(x^r+1)^m+x-2,\qquad D_n=1 .
\]
Then \(\deg P_n=(m-1)r\), the norms are bounded, and
\((2,2^r+1)\) is a point with \(P_n(2)\ne0\).
The polynomial is monic and its derivative reduces to one
at every prime dividing \(m\). It is therefore squarefree,
and there are \(mr\) simple finite branch points of index \(m\),
while the pole of order \(mr\) is unramified. The genus is therefore
\((m-1)(mr-2)/2\), which grows without bound.
\end{proof}

\subsection{A fixed base of arbitrary genus}
The same cancellation works on a fixed base, since a second
function on the curve has height at most linear in the height of
a nonconstant projection.

\begin{proposition}\label{prop:base}
Let \(B/\mathbb Q\) be a smooth geometrically integral projective
curve. Choose nonzero rational functions \(A,C,U,V,J\) on \(B\)
with \(F=U/V\) nonconstant. Consider normalized covers
\begin{equation}\label{eq:p5}
 D J(P)y^m=A(P)U(P)^n+C(P)V(P)^n,\qquad m\ge2.
\end{equation}
Under \eqref{eq:p3}, uniformly in \(m\) and \(D\) with \(T_m(D)\le T\)
fixed, for sufficiently large \(n\) all rational points
project to a fixed effectively computable finite set. This set
consists of the rational zeros and poles of the five functions
and the rational fibres of \(F\) over \(0,\pm1,\infty\).
Formula \eqref{eq:p1} completes the determination.\end{proposition}

\begin{proof}
Off this set write \(x=F(P)\), \(K=C(P)/A(P)\),
\(\lambda=D J(P)/(A(P)V(P)^n)\), giving
\(\lambda y^m=x^n+K\).
For \(K=c/d\) in lowest terms with \(d>0\), use
\(L=d a^n+c b^n\) and \(g=\gcd(d a^n,c b^n)\).
For \(a/b=x\) and \(H,h\) as above, if \(L\ne0\) we have
\[
 W\ge\min(|c|,d)H^n/g,\quad
 W\le2e^{h(K)}H^n,\quad
 R\le H^2 |cd|T_m(\lambda)|L|^{1/m}/g .
\]
For the last inequality, primes away from \(ab\) in the first
two reduced terms divide \(cd/g\), an integer since \(g\mid cd\).
A prime of \(L\) dividing \(b\) already divides \(ab\). At a
prime dividing \(d\) but not \(b\), \(L\) is a unit. At the
other primes use \(L=d b^n\lambda y^m\).
For \(L\ne0\) apply \eqref{eq:p3}, obtaining
\begin{equation}\label{eq:p6}
 \begin{aligned}
 (n(1-1/m)-2)h &\le (1+1/m)h(K)+\tfrac1m\log2+\log T_m(\lambda)\\
 &\quad+\max\{\log C_\epsilon,\delta(nh+h(K)+\log2)\}.
 \end{aligned}
\end{equation}
In particular, when \(1-1/m-2/n\ge1/10\), take
\(\epsilon=1/19\) to get
\begin{equation}\label{eq:p7}
 n h\le20\log C_{1/19}+31h(K)+20\log T_m(\lambda)+11\log2.
\end{equation}
If \(L=0\) simply use \(nh=h(K)\).
Now \(\log T_m(\lambda)\le\log T+2h((J/A)(P))+2h(V(P))\),
independent of the size of \(n\).
Each fixed function \(G\) on \(B\) has height at \(P\)
bounded by \(a_G h+b_G\) effectively. Indeed take an integral
relation \(Q(F,G)=0\) primitive in its second variable over
\(\mathbb Q[F]\), so its coefficients have no common zero.
After multiplying \(Q(a/b,Z)\) by \(b^{\deg_1 Q}\) its coefficients
are bounded by \(\|Q\|_1 H^{\deg_1 Q}\). The rational root theorem,
after removing zero factors, gives the desired estimate. Constant
functions are immediate. Since \(h\ge\log2\), \eqref{eq:p7} bounds \(n\).
When \(n\) is large the right side of \eqref{eq:p5} is not identically zero,
since \(F\) is nonconstant and \(F^n=-C/A\) is impossible by
degrees for \(n>\deg(C/A)/\deg F\).
\end{proof}

An important special case needs no asymptotic choice of the ratio
of the two exponents.
\begin{corollary}\label{cor:const}
Under \eqref{eq:p3}, for a fixed constant \(K\in\mathbb Q^\times\) and
a fixed \(T\ge1\) there is an effective
finite list of all nonexceptional abscissas and exponents for
\(\lambda y^m=x^n+K\), \(2\le m\le n,\ T_m(\lambda)\le T\),
whenever the genus is at least two.
\end{corollary}
\begin{proof}
Here \(x\notin\{0,\pm1,\infty\}\). The \(n\) roots of
\(x^n+K\) are simple, and the pole of order \(n\) has
\(\gcd(m,n)\) geometric branches. Thus
\(2g=(m-1)(n-1)-\gcd(m,n)+1\). For \(m=2\) we need \(n\ge5\).
For \(m=3\), the pair \(n=3\) has genus one, and for \(n=4\)
the genus is three. If \(n\ge m\ge4\) the product term is at
least \((m-1)^2\) and the subtraction costs at most \(m-1\).
Thus the minimal admissible
pairs \((m,n)\) are \((2,5),(3,4)\) in the coordinatewise order,
by Riemann--Hurwitz. Both meet the gap condition in \eqref{eq:p7}.
The right side of \eqref{eq:p7} is bounded, while \(h\ge\log2\).
In the omitted case \(L=0\) use \(nh=h(K)\).
Once \(n\) is bounded so is \(m\), and there are only finitely
many twist classes since exponents modulo \(m\) suffice.
The exceptional abscissas \(0,\pm1,\infty\) are handled by \eqref{eq:p1}.\end{proof}
\subsection{Simultaneous specialization for moving polynomials}
An additional consequence of the cancellation in \eqref{eq:p4} is full
degree in the fibres of products with sufficiently separated
indices. The number of factors can be arbitrarily large.
For an integer \(L\ne0\), write \(Q_1(L)=\prod_{q:\nu_q(L)=1}q\).

\begin{theorem}\label{thm:ppsim}
Assume \eqref{eq:p3}. Let \(n_i\) be a strictly increasing sequence,
\(P_i\in\mathbb Z[X]\setminus\{0\}\) of degree \(k_i<n_i\),
\(D_i\in\mathbb Q^\times\), \(m_i\ge2\). Suppose
\[
 \log\bigl(m_iT_{m_i}(D_i)\|P_i\|_1\bigr)=o(n_i),
 \qquad
 \limsup_{i\to\infty}
 \frac{2k_i+\sum_{j<i}n_j}{n_i}<1 .
\]
There is an index \(i_0\) such that for every finite selection
\(I\subseteq\{i_0,i_0+1,\ldots\}\), and every
\(x\in\mathbb Q\setminus\{0,\pm1\}\) with all selected \(P_i(x)\ne0\),
the fibre algebra of
\[
                   D_i y_i^{m_i}=x^{n_i}+P_i(x)
                   \qquad (i\in I)
\]
is a field of degree \(\prod_{i\in I}m_i\) over \(\mathbb Q\).
\end{theorem}
\begin{proof}
Write \(L_i=a^{n_i}+b^{n_i-k_i}G_i\) as in \eqref{eq:p4}, and
\(M_i=\|P_i\|_1\). All selected \(L_i\) are nonzero for
large enough \(i_0\) by the argument for \(L=0\).
Use the same radical estimate with \(\operatorname{rad}(L_i)\)
in place of \(T_m(D)|L|^{1/m}\), dropping the power condition.
This gives
\[
 \log\operatorname{rad}(L_i)\ge
 (n_i-k_i-2)h-\log M_i-
 \max\{\log C_\epsilon,\delta(n_i h+\log(1+M_i))\}.
\]
Since \(h\ge\log2\), first fixing \(\delta>0\) and then letting
it decrease gives an error \(o(n_i h)\) uniformly in \(x\).
Now \(\operatorname{rad}(L_i)^2\le |L_i|Q_1(L_i)\) and hence
\[
              \log Q_1(L_i)\ge (n_i-2k_i)h-o(n_i h).
\]
For the largest selected \(i\), remove from this product all
primes dividing the previous selected \(L_j\), and the
\(m_j T_{m_j}(D_j)\) for every selected \(j\), including \(i\).
The logarithmic loss is at most
\(\sum_{j<i}n_j h+o(n_i h)\).
Indeed each earlier selected numerator costs at most
\(n_j h+\log(1+M_j)\), and the sum of the \(o(n_j)\) errors
is \(o(n_i)\) since \(\sum_{j\le i}n_j=O(n_i)\).
The strict gap leaves a prime \(q\) of valuation one, prime
also to \(b\).

Adjoin the earlier radicals first. By induction this gives a field
of the product degree, unramified at \(q\). To see unramifiedness,
scale the earlier variables locally so the right sides are units,
possible since \(m_j\mid \nu_q(D_j)\). Their equations are then
finite \'etale over the local ring because \(q\nmid m_j\).
The last equation after the same scaling is Eisenstein at any
prime above \(q\). This proves the asserted field degree by induction.
\end{proof}

For instance take \(n_i=3^i,\ k_i\le n_i/5\), with bounded
coefficient norms and twist supports and \(2\le m_i\le n_i\).
The ratio in the hypothesis has upper limit at most \(9/10\).
One may even allow each polynomial to vary independently under
these bounds, since all estimates used are uniform.

\section{Heights from the ramification of a projection}\label{sec:fldheight}

An obstruction at a finite set of primes can destroy the reduction to
a primitive triple. A height bound can still give an exhaustive finite
problem. We give such bounds first for arbitrary ramification profiles,
then for simultaneous radicals with varying branch points and degrees.
The estimates in this section and the next use the number-field input below.
Their constants are effective but far too large for routine enumeration.

\subsection{Arithmetic input and a marked line}

Let \(L\) be a number field, \(d=[L:\mathbb Q]\),
\(\delta_L=d^{-1}\log|\operatorname{disc}(L)|\), and \(h\) the absolute
logarithmic Weil height with maximum norms. At a finite prime \(v\)
write \(\nu_v\) for the integral valuation, and
\(\lambda_v=d^{-1}\log N v\). For a finite set of such primes put
\(\mu_L(S)=\sum_{v\in S}\lambda_v\). For \(u\in L\setminus\{0,1\}\)
let \(R_L(u)\) be the mass of the primes where \(u\) or \(1-u\)
is not a unit. We adopt the following transcription of
Alp\"oge--Anonymous--Claude, \emph{AbcInequalityFields},
\texttt{SharpInequalityFixedDegree}, for each integer \(r\ge1\).
\begin{equation}\label{eq:fldabc}
 h(u)\le \frac{r+2}{r+1}\bigl(R_L(u)+\delta_L\bigr)+C_{d,r},
 \qquad C_{d,r}=2^{\,2^{\,((d+3)!)^{160}(r+2)^2}} .
\end{equation}
We use the fixed-degree formula in the statement file
\cite[lines 16--19, 42--44 and 64]{AAC}. The chosen normalization means that a multiplicative
valuation of one occurs exactly when the corresponding element
is a unit. The report \cite{MIT} records successful checks for the three
conjuncts of \texttt{AbcInequalityFields.Statement}. This transcription and the applications below
are outside the scope of those checks.

We use the Belyi method of \cite{Elkies,vF}, with the auxiliary
map constructed once on the target line. This permits reuse for
different covers. For related explicit estimates see \cite{CF}.

Take a finite Galois-stable set of geometric points of
\(\mathbb P^1_{\mathbb Q}\). Choose a rational Belyi map
\(\beta=[F:G]\) of degree \(b\) sending these points into
\(\{0,1,\infty\}\), with \(F,G\) integral homogeneous forms,
relatively prime and of degree \(b\). The construction can be made effective by
Khadjavi's method \cite{KH}. Enlarge the prescribed set by infinity when necessary. Factor
\[
 FG(F-G)=c\prod_{j\in J}H_j^{a_j}
\]
into distinct primitive irreducible integral forms \(H_j\), of degrees
\(d_j\), with \(c\in\mathbb Z\setminus\{0\}\).
Write \(\mathcal E_\beta=\beta^{-1}\{0,1,\infty\}\).
Riemann--Hurwitz gives
\(\sum_{j\in J}d_j=3b-(2b-2)=b+2\), since all ramification of
\(\beta\) lies above the three values.

For a form \(P\) let \(\|P\|_1\) be the sum of the absolute values
of its coefficients. Solve the two equations
\[
 W^{2b-1}=A_W F+B_W G,\qquad W=U,V,
\]
with rational homogeneous forms of degree \(b-1\) in \(U,V\).
The linear map is an isomorphism by coprimality and the dimension
\(2b\) on each side. Clear the denominators of the four forms by a
common positive integer \(M\). Put
\[
 L_\beta=\max_{W=U,V}(\|M A_W\|_1+\|M B_W\|_1),\qquad
 B_\beta=\log L_\beta+\log|c|+\sum_{j\in J}\log\|H_j\|_1 .
\]
At the infinite places use the triangle inequality, and at the
finite places the integral coefficients of the four scaled forms.
Multiplication over all places cancels \(M\) by the product formula
and gives \(b h(z)\le h(\beta(z))+\log L_\beta\).

Suppose \(z=[u:v_0]\in\mathbb P^1(L)\setminus\mathcal E_\beta\).
For each finite \(v\) define the local intersection multiplicity
\[
 k_{j,v}=\nu_v(H_j(u,v_0))-d_j\min\{\nu_v(u),\nu_v(v_0)\}.
\]
This nonnegative integer is independent of the representative.
The product formula and the archimedean triangle inequality give
\begin{equation}\label{eq:fldmass}
 \sum_v k_{j,v}\lambda_v\le d_j h(z)+\log\|H_j\|_1 .
\end{equation}
Indeed the sum of the finite valuations of \(H_j(u,v_0)\) with
weights \(\lambda_v\) is the mean of its archimedean logarithms,
and the subtracted minima give the finite part of \(d_j h(z)\).
The radical of \(\beta(z)\) is supported above the primes of \(c\)
and where some \(k_{j,v}>0\). After normalizing coordinates locally,
all three forms \(F,G,F-G\) are units everywhere else.
Thus the mass of the first set is at most \(\log|c|\), even when
\(L\) varies.

\subsection{A moving gap over number fields}\label{sec:gap}
The rational cancellation in \eqref{eq:p4} has a place-by-place
version. It is useful when the coefficient field varies. For a
polynomial \(P\in L[X]\) let \(A_L(P)\) be the sum of
\(\log\max(1,\|P\|_v)\) with normalized place weights, using the sum
of absolute coefficient values at archimedean embeddings and the
maximum coefficient norm at finite places. Explicitly, the finite
contribution is
\(\sum_v\max(0,-\min_j\nu_v([X^j]P))\lambda_v\), with valuation
of zero equal to infinity. For \(D\in L^\times\) write
\(U_{L,m}(D)=\sum_{v:\,m\nmid\nu_v(D)}\lambda_v\).

\begin{proposition}\label{prop:movinggap}
Assume \eqref{eq:fldabc}. Let \(D y^m=x^n+P(x)\) with
\(x,y\in L\), \(m\ge2\), \(0\ne P\in L[X]\) of degree \(k<n\),
\(D\ne0\), and \(xP(x)\ne0\). Write \(H=h(x)\),
\(A=A_L(P)\), \(U=U_{L,m}(D)\) and \(d=[L:\mathbb Q]\).
Then for every integer \(r\ge1\),
\[
 \left(n-k-\frac nm-2-\frac{n+k}{r+2}\right)H
 \le 3A+U+\delta_L+C_{d,r}+\log 2 .
\]
In particular fix a number field \(K\) and an absolute degree
bound \(d_0\). For \(L=K(x)\), \(d\le d_0\), set
\(c=((d_0+3)!)^{80}\). If
\[
 1-1/m-k/n\ge \frac{10c}{\sqrt{\log\log n}},
 \qquad A+U=o\bigl(n/\sqrt{\log\log n}\bigr),
\]
then for all sufficiently large \(n\) such a solution has \(x\)
a root of unity. More generally the same conclusion holds for
any \(L\) of degree at most \(d_0\) with
\(\delta_L=O(1+H)+o(n/\sqrt{\log\log n})\).
\end{proposition}
\begin{proof}
Set \(b=P(x)\), \(a=x^n\), \(c'=a+b\). We have
\(h(b)\le kH+A\) and \(h(c')\le nH+A+\log2\)
by local evaluation. If \(c'=0\), then \(nH=h(b)\) proves
the estimate. Otherwise put \(z=-a/b\). At every place with
\(|x|_v>1\), the contribution to \(h(z)\) is at least that of
\((n-k)\log|x|_v-\log\max(1,\|P\|_v)\), with the same weights.
The sum of these lower bounds is at least \((n-k)H-A\).
At finite places with \(x\) a unit and \(\nu_v(b)>0\),
the pole of \(z\) contributes at least \(\lambda_v\) to its height.
These places are disjoint from the first ones. Consequently their
total mass is at most \(h(z)-(n-k)H+A\).

For the radical of \(z\), nonunit places of \(x\) cost at most
\(2H\). At unit places of \(x\), negative valuation of \(b\)
costs at most \(A\) in total by evaluation. Positive valuation
was just treated. At the remaining places the only possible
contribution comes from \(\nu_v(c')>0\), since \(1-z=c'/b\).
Outside the support charged by \(U\), such a valuation is at least
\(m\). The sum of all positive valuations of \(c'\), with weights,
is at most \(h(c')\). Thus
\[
 R_L(z)\le 2H+h(z)-(n-k)H+2A+U+(nH+A+\log2)/m.
\]
Use \eqref{eq:fldabc} in the form
\(h(z)-R_L(z)\le h(z)/(r+2)+\delta_L+C_{d,r}\)
and bound \(h(z)\le(n+k)H+A\). Since \(2+1/m+1/(r+2)<3\),
this proves the first assertion.

Take \(r+2=\lfloor\sqrt{\log\log n}/(2c)\rfloor\). Eventually
\(r+2\ge\sqrt{\log\log n}/(4c)\) and
\(\log C_{d,r}\le(\log2)2^{(\log\log n)/4}\), so
\(C_{d,r}=n^{o(1)}\). The coefficient of \(H\) on the left is
at least \(2cn/\sqrt{\log\log n}-2\). Off torsion \(H\) has
a positive lower bound by Northcott, so the asserted size
conditions contradict the estimate after division by
\(nH/\sqrt{\log\log n}\). For \(L=K(x)\) the bound
\(\delta_L=O_{K,d_0}(1+H)\) follows from the generator argument
in Section~\ref{sec:nonab} and the polynomial discriminant
estimate in Corollary~\ref{cor:fldsmall}, both independent of
this proposition.
\end{proof}

\subsection{The local condition and its failure}

Assign to the marked forms \(H_j\) weights \(w_j\in[1,\infty]\).
Give the remaining forms weight one, and put \(1/\infty=0\).
Define
\[
 \Delta=\sum_{j\in J}d_j(1-1/w_j)-2,\qquad
 E(z)=\sum_v\lambda_v
 \left(\mathbf1_{\{\max_j k_{j,v}>0\}}-\sum_j k_{j,v}/w_j\right)_+ ,
\]
where \((t)_+=\max\{t,0\}\). Thus \(E(z)\) charges only primes
at which the prescribed weighted contact fails, with a charge at
most one per prime before multiplication by \(\lambda_v\).

\begin{theorem}\label{thm:fldheight}
For the data above, subject to \eqref{eq:fldabc},
\begin{equation}\label{eq:fldbound}
 \left(\Delta-\frac{b}{r+2}\right)h(z)
 \le \delta_L+E(z)+B_\beta+C_{d,r}.
\end{equation}
When \(E(z)\le T\) and \(\Delta>0\), choose \(r\) with
\(r+2\ge2b/\Delta\). Then
\[
 h(z)\le \frac{2}{\Delta}
       \bigl(\delta_L+T+B_\beta+C_{d,r}\bigr).
\]
\end{theorem}
\begin{proof}
The radical estimate and \eqref{eq:fldmass} give
\[
 R_L(\beta(z))
 \le\log|c|+E(z)+\sum_j
       \frac{d_j h(z)+\log\|H_j\|_1}{w_j}.
\]
The coefficient of \(h(z)\) on the right is \(b-\Delta\).
Apply \eqref{eq:fldabc} with argument \(\beta(z)\), multiply by
\((r+1)/(r+2)\), and use the lower bound for \(h(\beta(z))\).
Enlarging the nonnegative constants gives \eqref{eq:fldbound}.
\end{proof}

For three marks \(0,1,\infty\) one can use the identity, with
\(b=1\), \(B_\beta=\log2\) and
\(\Delta=1-1/w_0-1/w_1-1/w_\infty\).
Divisibility of the local contact by \(w_j\) is sufficient for
integral weights, but the estimate only needs contact at least
\(w_j\) when positive. Infinite weight means avoidance outside the
allowed primes. For integral weights including infinity, every positive
\(\Delta\) is at least \(1/42\). Indeed, omitting weights one and
repeating each weight \(d_j\) times, five or more remaining weights
give \(\Delta\ge1/2\). With four the first positive value is at least
\(1/6\). For three in increasing order the maximal sum of reciprocals
below one occurs at \((2,3,7)\).
Indeed the other possibilities for the first two entries are
\((2,4)\) with last entry at least five, \((2,b')\) with
\(b'\ge5\), \((3,3)\) with last entry at least four,
\((3,b')\) with \(b'\ge4\), or smallest entry at least four.
Their reciprocal sums are bounded by \(19/20,9/10,11/12,5/6,3/4\),
respectively. For a triple, two entries equal to two preclude a positive gap. This gives a uniform
choice \(r+2\ge84b\).

\subsection{A correction for points of higher degree}

Let \(f:C\to\mathbb P^1_{\mathbb Q}\) be a finite morphism of smooth
projective geometrically integral curves. For each marked closed point
\(H_j=0\) write \(e_{j,1},\dots,e_{j,t_j}\) for the ramification indices
above any one of its geometric points. Galois permutes the lists.
Choose a finite set \(S\) of rational primes such that outside \(S\)
the following reduction statement holds. The source has a proper smooth
model, the marked points and the reduced inverse images have disjoint
geometric sections after unramified extension, and the pullbacks of
the marked divisors have these multiplicities. Such a set exists by
spreading out the curve, the map and the finitely many divisor
equalities, inverting also the discriminants and resultants needed
for the marked sections. For an explicit bound one may supply any
set verified to have these properties. Put \(s(S)=\sum_{q\in S}\log q\).

Let \(P\) be a closed point and put \(z=f(P)\), \(L=\mathbb Q(z)\),
\(K=\mathbb Q(P)\), \(d=[L:\mathbb Q]\), \(\ell=[K:L]\).
For a marked \(j\) define the positive integer
\begin{equation}\label{eq:fldsemi}
 w_j(\ell)=\min\left\{k\ge1:
   \ell\in\sum_{i=1}^{t_j}
          \frac{e_{j,i}}{\gcd(e_{j,i},k)}\mathbb Z_{\ge0}\right\}.
\end{equation}
The minimum is at most \(\min_i e_{j,i}\).
Unmarked forms still have weight one. Use \(\Delta_\ell\) for the
resulting value of \(\Delta\).

\begin{corollary}\label{cor:fldsmall}
Assume \eqref{eq:fldabc}. Outside the finite fibres over \(\mathcal E_\beta\), inequality
\eqref{eq:fldbound} holds for these weights with \(E(z)\le s(S)\).
If \(d,\ell\) are fixed and \(\Delta_\ell>2(d-1)\), the corresponding
closed points can be determined by a finite search. Specifically,
whenever the denominator is positive,
\begin{equation}\label{eq:fldsmall}
 h(z)\le
 \frac{(d-1)\log2+s(S)+B_\beta+C_{d,r}}
      {\Delta_\ell-2(d-1)-b/(r+2)} .
\end{equation}
\end{corollary}
\begin{proof}
At a prime \(v\) of \(L\) outside \(S\) with \(k_{j,v}=k>0\),
extend \(P\) over each local valuation ring of \(K\) at \(w\mid v\)
by properness. After unramified extension the local equation of
the marked divisor pulls back to a unit times an \(e_{j,i}\)-th
power of the local parameter of the reduced inverse image. Its
valuation is \(e(w/v)k\), since the local branch of \(H_j=0\)
is simple and the other branches are units there. Hence for
some \(i=i(w)\) the integer \(e_{j,i}/\gcd(e_{j,i},k)\) divides
\(e(w/v)\). Summing \(e(w/v)f(w/v)\) over \(w\mid v\) gives
\(\ell\), proving the necessary condition in \eqref{eq:fldsemi}.
Thus \(k\ge w_j(\ell)\), and the total defect is at most \(s(S)\).
The numerical condition is only necessary, since it forgets the
residue fields of the branches.

To remove the varying discriminant, one has
\(\delta_{\mathbb Q(z)}\le(d-1)(2h(z)+\log2)\).
Indeed write the primitive minimal polynomial as
\(\sum_{i=0}^d a_i T^{d-i}\). Its discriminant is divisible by
the field discriminant, as follows by taking the lattice with
basis \(1,\sum_{i=0}^{j-1}a_i z^{j-i}\) for \(1\le j<d\).
At places where \(z\) is integral all these combinations are integral. The latter elements are integral also where \(z\) has a pole, by
using the equal expression \(-\sum_{i=j}^d a_i z^{j-i}\).
The triangular change of basis gives the polynomial discriminant.
For the conjugates \(z_i\), use
\(|z_i-z_j|\le2\max(1,|z_i|)\max(1,|z_j|)\) in that discriminant
and \(|a_0|\prod_i\max(1,|z_i|)=\exp(dh(z))\).
The point at infinity may always be checked separately.
Substitution gives \eqref{eq:fldsmall}. For a height bound \(B\),
the minimal polynomial coefficients have absolute value at most
\(2^d\exp(dB)\) by the same product formula. Enumerate these
polynomials and solve the finite fibres on the normalization,
including the omitted fibres. This establishes effectiveness
given the stated data, with no efficiency assertion.
\end{proof}

When all indices above a mark equal \(e_j\), the test is
\(e_j\mid k\ell\), so the weight is exactly \(e_j/\gcd(e_j,\ell)\). For geometrically Galois covers of degree
\(N\) with all branch points marked, Riemann--Hurwitz gives
\(\Delta_1=(2g(C)-2)/N\). Thus every such projection with
\(g(C)>1\) yields an effective search for rational points.
For a fixed ground field \(K_0\), one may instead work directly in
\(L=K_0\) for \(K_0\)-rational points, using the weights at \(\ell=1\)
and the known discriminant. With fixed marked support and bounded
\(s(S)\), the bound is independent of genus and cover degree.

For a hyperelliptic double cover of genus \(g\ge2\) the \(2g+2\)
branch points give \(\Delta_1=g-1\). For a point of absolute degree \(d\), the relative degree
over its image is either one or two. In the former case
\(g-1>2(d-1)\) for \(d\le\lfloor g/2\rfloor\).
Thus for every \(d\le\lfloor g/2\rfloor\) the points of degree \(d\) are determined
by a finite search except for the degree-two fibres over points of
degree \(d/2\). Such fibres are possible only when \(d\) is even.
For them both sheets can be conjugate, and
\(w_j(2)=1\) at every mark. This loss is unavoidable already for
quadratic points above rational abscissas.

For the normalization of \(Y^m=A\prod_j H_j(z,1)^{a_j}\) with
\(A\in\mathbb Q^\times\), the contact test can be applied without a
smooth reduction model of the cover. Include infinity and compute its
exponent as minus the sum of the finite exponents with their degrees.
Outside primes of collisions and of nonzero valuation of \(A\)
modulo \(m\), the equation itself gives
\(m\mid a_j e(w/v) k_{j,v}\) in a local chart. Indeed all other
homogeneous factors are units in normalized local coordinates, and
the exponent at infinity makes the total degree zero. This proves
the claimed bound with \(e_j=m/\gcd(m,a_j)\), even in residue
characteristics dividing \(m\). The same test applies to simultaneous
equations by taking the least common multiple of their local indices.
For fixed branch support, the set of exceptional primes here need
not grow with the radical degrees.

\section{Simultaneous radicals of arbitrary orders}\label{sec:fldrad}

The previous section bounds the height of a projection when a
point exists. We now bound the degree of every closed point
in a fibre from below, with equality for the least degree in an
untwisted system. The branch polynomials on the auxiliary line
will be fixed. Their pullbacks, the number of equations, the
exponents of their factors and the radical orders can vary.
The arithmetic input throughout is \eqref{eq:fldabc}.

\subsection{Primes with a simple zero}

Let \(F_1,\ldots,F_k\in\mathbb Z[T]\) be distinct up to sign,
nonconstant, primitive and irreducible, with \(F_j(0)\ne0\).
Use the construction of Section~\ref{sec:fldheight} with the roots of
these polynomials and the two points \(0,\infty\) marked. Relabel
the forms so that \(H_j(T,1)=F_j(T)\) for \(1\le j\le k\).
Here \(d_j=\deg F_j\). For \(z\in L^\times\) put
\[
 \sigma_L(z)=\sum_{\nu_v(z)\ne0}\lambda_v .
\]
For a finite set \(S\) of primes of \(L\), write
\(M_j(z,S)=\sum_{v\notin S,\ k_{j,v}=1}\lambda_v\).

\begin{lemma}\label{lem:fldone}
Assume \eqref{eq:fldabc}. For \(z\notin\mathcal E_\beta\), \(1\le j\le k\), one has
\begin{equation}\label{eq:fldone}
 M_j(z,S)\ge
 \left(d_j-\frac{2b}{r+2}\right)h(z)
 -2\bigl(B_\beta+C_{d,r}+\delta_L+\sigma_L(z)\bigr)-\mu_L(S).
\end{equation}
\end{lemma}
\begin{proof}
The two marked forms for \(0,\infty\) together contribute
\(\sigma_L(z)\) to the upper bound for the radical.
For the one selected \(j\), retain the mass
\(T_j=\sum_{k_{j,v}>0}\lambda_v\) without multiplicity.
All remaining forms have total degree \(b-d_j\). Applying
\eqref{eq:fldmass} to them and comparing with the lower bound
from \eqref{eq:fldabc} gives
\[
 T_j\ge (d_j-b/(r+2))h(z)-\delta_L-\sigma_L(z)
        -B_\beta+\log\|H_j\|_1-C_{d,r}.
\]
The contribution at a place with \(k_{j,v}\ge2\) to
\(2T_j-\sum_v k_{j,v}\lambda_v\) is nonpositive. Hence this
difference bounds the mass of simple zeros from below.
Use \eqref{eq:fldmass} once more and subtract \(\mu_L(S)\).
\end{proof}

Thus \(M_j(z,S)/h(z)\to d_j\) uniformly as \(h(z)\to\infty\)
in bounded degree under the hypotheses
\(\delta_L+\sigma_L(z)+\mu_L(S)=o(h(z))\).
First fix \(r\), then let it increase, using \eqref{eq:fldmass}
for the upper bound. For related radical methods in dynamics
see Gratton, Nguyen and Tucker \cite{GNT}. Here the two further marked points account
for the low multiplicative support of the argument.

\subsection{The degree read from the exponent matrix}

Take any finite system
\begin{equation}\label{eq:fldsystem}
 t_i^{m_i}=B_i=A_i\prod_{j=1}^k F_j(z)^{a_{ij}},
 \qquad m_i\ge2,\quad a_{ij}\in\mathbb Z,\quad A_i\in L^\times
 \quad(1\le i\le s).
\end{equation}
Use the finite group homomorphism
\begin{equation}\label{eq:fldphi}
 \Phi:\bigoplus_{i=1}^s\mathbb Z/m_i\mathbb Z
       \longrightarrow(\mathbb Q/\mathbb Z)^k,\qquad
 (c_i)\longmapsto
 \left(\sum_i c_i a_{ij}/m_i\bmod\mathbb Z\right)_{j=1}^k .
\end{equation}
Set \(M=|\operatorname{im}\Phi|\).
Let \(S_0\) consist of the rational primes dividing two, any leading
or constant coefficient of the \(F_j\), or any pairwise resultant.
Let \(S\) consist of primes above \(S_0\) and those \(v\) with
\(\nu_v(z)=0\) and \(m_i\nmid\nu_v(A_i)\) for at least one \(i\).

\begin{theorem}\label{thm:fldrad}
Assume \eqref{eq:fldabc}. Suppose \(z\notin\mathcal E_\beta\)
and the right hand side of
\eqref{eq:fldone} is positive for all \(j\), for some \(r\ge1\).
Then every solution of \eqref{eq:fldsystem} satisfies
\[
              M\mid [L(t_1,\ldots,t_s):L].
\]
If each \(A_i\) is an \(m_i\)-th power in \(L\), there is a
solution of degree exactly \(M\). If \(\Phi\) is injective, for any
admissible \(A_i\) the fibre algebra is a field of degree
\(\prod_i m_i\). The hypotheses have no term for the prime divisors
of the \(m_i\).
\end{theorem}
\begin{proof}
For each \(j\) there is a prime \(v_j\notin S\) with \(k_{j,v_j}=1\).
By the constant and leading coefficient exclusions, \(z\) is a unit
there. By the resultant exclusions all \(F_{j'}(z)\) for \(j'\ne j\)
are units. Hence these are distinct odd primes of \(L\), and
\begin{equation}\label{eq:flddiag}
              \nu_{v_j}(B_i)\equiv a_{ij}\pmod{m_i}.
\end{equation}

Fix a rational prime \(p\) dividing some \(m_i\). We first verify
the required cyclotomic descent. Write \(L_0=L(\mu_p)\) for \(p\)
odd and \(L_0=L(\mu_4)\) for \(p=2\), where \(\mu_u\) denotes the
group of \(u\)-th roots of unity. Put
\(L_\infty=\bigcup_{a\ge1}L(\mu_{p^a})\).
If \(b_0\in L_0^\times\) is a \(p^a\)-th power in \(L_\infty\),
then
\begin{equation}\label{eq:fldcyclo}
 b_0\in(\mu_{p^\infty}\cap L_0)\,L_0^{\times p^a}.
\end{equation}
For \(a=1\), take the largest \(j\) with \(\mu_{p^j}\subset L_0\),
so \(j\ge2\) when \(p=2\). Each finite layer above \(L_0\)
has cyclic \(p\)-group Galois group, by the action on roots of
unity and cyclicity of the units congruent to one modulo \(p\)
(or four when \(p=2\)) in the corresponding residue ring.
Thus the unique degree-\(p\) subextension of the union is
\(L_0(\zeta_{p^{j+1}})\), for a primitive root \(\zeta_{p^{j+1}}\).
Indeed adjoining this root has degree \(p\), since its \(p\)-th
power belongs to \(L_0\) and the root itself does not.
A \(p\)-th root of \(b_0\) either lies in \(L_0\) or generates
that subextension, as its conjugates are obtained by multiplication
by \(p\)-th roots of unity. In the latter case divide it by a power
of \(\zeta_{p^{j+1}}\) with the same eigenvalue under a generator.
The quotient belongs to \(L_0\), proving the first step.
For \(a>1\), write \(b_0=\xi c^p=y^{p^a}\) by the first step,
where \(c\in L_0^\times\), \(\xi\in\mu_{p^\infty}\cap L_0\) and
\(y\in L_\infty\). The ratio \(y^{p^{a-1}}/c\) has \(p\)-th
power \(\xi\), so it is a root of unity of \(p\)-power order.
Choose \(\theta\in\mu_{p^\infty}\) with
\(\theta^{p^{a-1}}=y^{p^{a-1}}/c\). Then
\(c=(y/\theta)^{p^{a-1}}\) in \(L_\infty\).
Induction writes \(c=\xi' c_1^{p^{a-1}}\) over \(L_0\), whence
\(b_0=\xi(\xi')^p c_1^{p^a}\), as required.
It follows that for \(b_0\in L^\times\) as above,
\(p^a\mid\nu_{v_j}(b_0)\) for every \(j\).
Indeed \(L_0/L\) has degree dividing \(p-1\) for odd \(p\)
and is unramified at the selected odd primes for \(p=2\).
More precisely, \eqref{eq:fldcyclo} makes
\(\nu_{w}(b_0)=e(w/v_j)\nu_{v_j}(b_0)\) divisible by \(p^a\)
for every \(w\mid v_j\) of \(L_0\). In both cases \(p\nmid e(w/v_j)\),
including the possibility that \(v_j\) itself lies over an odd \(p\).

Write \(h_i=\nu_p(m_i)\), \(h=\max_i h_i\), and put
\(u_i=t_i^{m_i/p^{h_i}}\). Over \(E=L(\mu_{p^h})\) the splitting
field \(E(u_1,\ldots,u_s)\) has Galois group \(G_p\) embedded
in \(\prod_i\mu_{p^{h_i}}\) by the coordinate quotients.
An element \((c_i)\) of the dual group
\(\bigoplus_i\mathbb Z/p^{h_i}\mathbb Z\) annihilates \(G_p\)
exactly when \(\prod_i u_i^{c_i}\in E\). In this case
\(\prod_i B_i^{c_i p^{h-h_i}}\) is a \(p^h\)-th power in \(E\).
By \eqref{eq:fldcyclo} and \eqref{eq:flddiag} this implies
\[
                 \sum_i c_i a_{ij}/p^{h_i}\in\mathbb Z
                 \quad\text{for every }j .
\]
Thus the annihilator is contained in the kernel of the restriction
of \(\Phi\) to its \(p\)-primary domain, identified by
\(c_i\mapsto c_i m_i/p^{h_i}\). Write \(C_p=\bigoplus_i\mathbb Z/p^{h_i}\mathbb Z\) and
let \(\Phi_p\) be this restriction. The perfect coordinate
pairing identifies the annihilator \(G_p^\perp\) with the dual
of \((\prod_i\mu_{p^{h_i}})/G_p\). Since a finite abelian group
and its character group have equal order by cyclic decomposition,
\[
 |G_p|=[C_p:G_p^\perp]=
 [C_p:\ker\Phi_p]\,[\ker\Phi_p:G_p^\perp]
 =p^{\nu_p(M)}[\ker\Phi_p:G_p^\perp].
\]
Here the image of the primary domain is the primary part of the
image because the other primary domains have coprime orders.
Because \(E/L\) is Galois, the degree of \(E(u_i:1\le i\le s)/E\)
divides \([L(u_i:1\le i\le s):L]\), by the intersection formula. Indeed restriction identifies the
Galois group after adjoining \(L(u_i:1\le i\le s)\) to \(E\)
over that latter field with the subgroup of
\(\operatorname{Gal}(E/L)\) fixing the intersection, by taking
fixed fields. The tower formula therefore gives
\([E(u_i):E]=[L(u_i):E\cap L(u_i)]\), with the complete list
of indices understood.
The latter divides \([L(t_i:1\le i\le s):L]\).
Multiplying the relatively prime divisibilities proves the claim.

If the \(A_i\) can be scaled away, let \(m\) be the least common
multiple of the \(m_i\), choose \(w_j^m=F_j(z)\), and use
\(t_i=\prod_j w_j^{a_{ij}m/m_i}\) after scaling. Products
of the \(t_i\) with exponent vectors having equal image under
\(\Phi\) differ by elements of \(L^\times\). Thus at most \(M\)
monomials span the generated algebra, which is a field since it
is a finite-dimensional domain. This proves equality for this
choice. Finally, for injective \(\Phi\), the degree lower bound
equals the dimension of the full fibre algebra, forcing that
algebra to be a field.
\end{proof}

\subsection{Moving branch sets and a finite list of fibres}

Let \(z=x^n\), with \(x\ne0\) algebraic and not a root of unity.
Take \(L=\mathbb Q(x)\) and \(d\le D\).
Suppose the primes of \(S\) outside those above \(S_0\) have mass
at most \(a h(x)+c_0\), for fixed \(a,c_0\ge0\).
This is automatic for \(A_i=b_i x^{u_i}\) when the rational constants
\(b_i\) are supported on a fixed set of primes. It also holds for
twists from a fixed finite list of rational functions and their
multiplicative group, away from their zeros and poles. Indeed for
each nonzero rational function \(P/Q\) with integral polynomials
of degrees at most \(l\), the homogeneous triangle inequality gives
\[
 h(P(x)/Q(x))\le l h(x)+
            \log\max(\|P\|_1,\|Q\|_1).
\]
The mass of its zeros and poles at finite places after evaluation is
at most twice this height. The union of these supports for the
generators suffices whatever powers occur in the twists.

\begin{corollary}\label{cor:fldpower}
Assume \eqref{eq:fldabc}. Choose \(r\ge1\) with \(r+2\ge4b\) and put
\[
 \eta_D=\frac{\log(1+5^{1-D^2})}{2D},\qquad
 U_D=2(B_\beta+C_{D,r})+2(D-1)\log 2+s(S_0)+c_0 .
\]
For every integer
\begin{equation}\label{eq:fldthreshold}
                 n>8D+2a+2U_D/\eta_D
\end{equation}
the conclusions of Theorem~\ref{thm:fldrad} hold simultaneously
for all the indicated \(x\) and systems. In particular, for
injective \(\Phi\) and \(D\ge\prod_i m_i-1\), every closed point
of absolute degree below \(\prod_i m_i\) on the normalization
lies above \(0,\infty\), a zero or pole of the twist generators,
or a root of unity of order \(j\) with \(\varphi(j)\le D\).
The last assertion presumes a system over \(\mathbb Q\), with
twists given by the rational functions just described.
\end{corollary}
\begin{proof}
Write \(H=h(x)\). We have \(H\ge\eta_D\).
If \(x\) is not integral then \(H\ge(\log2)/D\).
For integral \(x\), some conjugate \(y\) has modulus
larger than one. If this failed, all the positive powers of \(x\)
would be algebraic integers of degree at most \(D\) with conjugates
of modulus at most one. Their monic minimal polynomials would have
integer coefficients bounded by \(2^D\), so two powers would agree.
If \(H<(\log2)/D\), every conjugate has modulus
less than two. The nonzero algebraic integer \(y\overline y-1\)
has degree at most \(D^2\) and all its conjugates have modulus
at most five. Its absolute norm gives
\(|y|^2-1\ge5^{1-D^2}\), proving the assertion.

Every finite element of \(\mathcal E_\beta\) has height at most
\(B_\beta\), since for a root \(\alpha\) of a degree-\(l\)
factor \(P\), \(l h(\alpha)\) is the logarithm of its Mahler
measure. This is the mean of \(\log|P(e^{i\theta})|\)
by Jensen's formula and is bounded by \(\log\|P\|_1\). Hence \(h(z)=nH>B_\beta\) excludes that set.
Now \(\sigma_L(x^n)=\sigma_L(x)\le2H\), and the proof of
Corollary~\ref{cor:fldsmall} gives \(\delta_L\le(D-1)(2H+\log2)\).
The right hand side of \eqref{eq:fldone} is at least
\((n/2-4D-a)H-U_D>0\) since \(d_j\ge1\).
This proves the field assertions. Away from the specified exceptional
abscissas the equations are finite \'etale near \(x\), so the
calculation gives the fields also on the normalization. A point
of absolute degree less than \(\prod_i m_i\) has an abscissa
of degree at most \(D\), which proves the final assertion.
\end{proof}

For rational points take \(D=1\) regardless of how large the
radical orders are. The same argument works for noninjective
\(\Phi\) if \(M>1\), with \(M\) in place of \(\prod_i m_i\) for
the degree exclusion. With twists \(b_i X^{u_i}\), an injective
\(\Phi\) also ensures geometric integrality. Indeed, over
\(\overline{\mathbb Q}(X)\) a root of \(F_j(X^n)\) is simple,
nonzero and disjoint from the other factors. Its valuations give
the \(j\)-th column of the exponent matrix. Since all roots of
unity are already present, the annihilator argument of
Theorem~\ref{thm:fldrad} gives the full degree directly.

For clarity, at any exceptional abscissa with residue field \(L\),
write each right hand side in a uniformizer \(t\) of the base line
as \(t^{u_i}V_i(t)\), \(V_i(0)\ne0\). Put
\(\lambda=\operatorname{lcm}_i(m_i/\gcd(m_i,u_i))\).
The geometric points in the normalized fibre are the orbits of
\[
 \{(\xi_i):\xi_i^{m_i}=V_i(0)\},\qquad
 \omega\cdot(\xi_i)=(\omega^{\lambda u_i/m_i}\xi_i)_i,\quad
 \omega\in\mu_\lambda .
\]
Indeed over \(\bar L\) each unit \(V_i(t)/V_i(0)\) has a unique
\(m_i\)-th root with constant term one in the formal series ring.
Substitute \(t=s^\lambda\) and multiply these roots by
\(\xi_i s^{\lambda u_i/m_i}\). Changing the choice of \(s\)
gives precisely the displayed action. This describes all the
branches since there are \(\prod_i m_i\) distinct solutions over
\(\bar L((s))\) and the cyclic extension over \(\bar L((t))\)
is Galois. The orbits fixed by \(\operatorname{Gal}(\bar L/L)\)
give the \(L\)-rational points. Larger Galois orbits give the
other residue degrees. Thus even a singular affine fibre can be
tested by finite algebra.

\paragraph{Two families with unbounded genus.}
Take
\[
             F_1(T)=T^2+T+2,\qquad F_2(T)=T^2-T+3.
\]
The discriminants are \(-7,-11\), so these are distinct
irreducibles. For \(n\) satisfying \eqref{eq:fldthreshold} with
\(D=1\), \(a=c_0=0\), and this fixed pair of factors, the genus
\(n-1\) curve \(Y^2=F_1(X^n)\) has precisely the two points at
infinity, \((1,\pm2)\), and also \((-1,\pm2)\) when \(n\) is even.
Indeed \(F_1(0)=F_1(-1)=2\) and \(F_1(1)=4\).
Now add \(Z^3=F_2(X^n)\). The matrix map is injective.
None of the three finite exceptional rational abscissas survives,
since \(F_2(0)=F_2(1)=3\) and \(F_2(-1)=5\).
At infinity the leading units are one and the inertia order is
\(\lambda=3/\gcd(3,n)\). The first radical gives two rational
signs. For the cubic there is one orbit if \(\lambda=3\), and
exactly one rational root if \(\lambda=1\). This gives exactly
two rational points on the simultaneous cover. Riemann--Hurwitz
gives
\[
 2g-2=6\bigl(-2+2n(1-1/2)+2n(1-1/3)+1-1/\lambda\bigr).
\]
Hence \(g=7n-5\) for \(3\mid n\), and \(g=7n-3\) otherwise.
The cutoff here is theoretical. In particular it supplies no
small numerical starting index for these last two families.

\subsection{The discriminant of every solution field}\label{sec:flddiscr}

There is also a discriminant formula independent of the number
of equations. The cost of wild ramification is governed by the
least common multiple of the orders.
\begin{theorem}\label{thm:raddisc}
Continue to fix \(F_1,\ldots,F_k\), and let the data of
\eqref{eq:fldsystem} vary with \(h(z)\to\infty\), \(d\) bounded
and
\[
 \delta_L+\sigma_L(z)+\mu_L(S)+\log N=o(h(z)),\qquad
 N=\operatorname{lcm}_i m_i,\qquad
 e_j=\operatorname{lcm}_{i}\frac{m_i}{\gcd(m_i,a_{ij})}.
\]
For \emph{any} choice of solution field \(E=L(t_1,\ldots,t_s)\)
one has, under \eqref{eq:fldabc},
\begin{equation}\label{eq:flddiscr}
 \frac{\log\operatorname{Norm}_{L/\mathbb Q}\mathfrak d_{E/L}}{[E:\mathbb Q]h(z)}
 =\frac{\delta_E}{h(z)}+o(1)
 =\sum_{j=1}^k d_j(1-1/e_j)+o(1).
\end{equation}
Here \(\mathfrak d_{E/L}\) is the relative discriminant. The indices
\(e_j\) can vary in this formula and \(\Phi\) need not be injective.\end{theorem}

\begin{proof}
Enlarge \(S\) by the support of \(z\) and by primes dividing \(N\).
The added mass is at most \(\sigma_L(z)+\log N\).
By Lemma~\ref{lem:fldone}, for each \(j\) the remaining simple
zeros of \(F_j\) have mass \(d_jh(z)+o(h(z))\), and the sets are
disjoint. At such a prime \(v\) the ramification index \(e(w/v)\) at
every place \(w\) above it in \(E\) is exactly \(e_j\). Indeed
\[
 m_i\nu_w(t_i)=e(w/v)\nu_v(B_i),\qquad
 \nu_v(B_i)\equiv a_{ij}\pmod{m_i}
\]
gives \(m_i/\gcd(m_i,a_{ij})\mid e(w/v)\) for each \(i\).
Taking the least common multiple proves one divisibility.
Conversely all unit radicals are unramified by Hensel's lemma,
as the residue characteristic is prime to every \(m_i\).
Over a finite unramified extension containing the unit roots and
the necessary roots of unity, adjoining an \(e_j\)-th root of a
uniformizer therefore suffices. In fact, if \(\varpi\) is the
uniformizer, the exponent \(\nu_v(B_i)/m_i\) belongs to
\(e_j^{-1}\mathbb Z\), and the remaining factor of \(t_i\) is a
unit root. This proves the reverse divisibility. The corresponding
different exponent is \(e_j-1\) by tame ramification. With \(f_w\)
the residue degree over \(v\), the normalized contribution is
\[
 \frac{\lambda_v}{[E:L]}\sum_{w\mid v} f_w(e_j-1)
 =\left(1-\frac{1}{e_j}\right)\lambda_v,
\]
using \(\sum_{w\mid v}f_w e_j=[E:L]\).

By \eqref{eq:fldmass}, places of higher positive contact have
mass \(o(h(z))\). At all remaining primes outside the enlarged set,
the equations become unit equations after local scaling and give
unramified extensions. It remains to bound the contribution from
the enlarged set and the higher contacts, including wild primes.
At each prime \(v\), the local splitting degree divides
\(J=N^{d+2}\varphi(N)\), independently of the number of equations.
To see this, put \(K=L_v\) and \(U=\mathcal O_K^\times\).
The valuation contributes a factor \(N\) to
\(|K^\times/K^{\times N}|\).
For the units write \(U_c=1+\mathfrak p_v^c\) and
\(t=\nu_v(N)\). For \(c>t\) the binomial formula and Hensel's
lemma at 1 give \(U_c^N=U_{c+t}\). Indeed for \(y\in U_{c+t}\)
the initial error in \(X^N-y\) has valuation at least \(c+t>2t\)
and the resulting root is congruent to 1 modulo \(\mathfrak p_v^c\).
The kernel of the power map \(U/U_c\to U/U_{c+t}\) is therefore
the image of the \(N\)-th roots of unity in \(K\). Its order
divides \(N\), and the cokernel has order equal to this kernel
order times \(|\mathcal O_K/\mathfrak p_v|^t\).
If \(v\mid\ell\) has absolute ramification index \(e_v\)
and residue degree \(f_v\), this latter factor is
\(\ell^{f_v e_v\nu_\ell(N)}\mid N^d\) since \(f_v e_v\le d\).
Consequently \(|K^\times/K^{\times N}|\) divides \(N^{d+2}\).
After adjoining \(\mu_N\) the remaining Galois group embeds in
the characters of this quotient with values in \(\mu_N\), on
enlarging to the splitting field of all \(N\)-th radicals from
\(K\). Indeed the characters send a class to the quotient of a
conjugate of its radical by that radical. They are well defined
because the roots of unity are fixed, and separate automorphisms.
Together with the cyclotomic degree, which divides \(\varphi(N)\),
this proves the claim about \(J\).

Thus every local ramification index \(e\) divides \(J\).
The different exponent with the integral
valuation upstairs is at most \(e-1+e\nu_v(e)\). Indeed pass
to the maximal unramified subextension and take the derivative
of the Eisenstein polynomial of a uniformizer, which generates
the different \cite[Ch.~III]{Serre}. The nonzero derivative terms have distinct
valuations modulo \(e\). Indeed, for the polynomial
\(\sum_{a=0}^e b_a X^a\), \(b_e=1\), a nonzero term
\(a b_a\varpi^{a-1}\) at the upstairs uniformizer has valuation
\(e\nu(a b_a)+a-1\), with \(\nu\) the normalized valuation
on the unramified intermediate field. Thus the minimum is unique
and is at most the value \(e\nu_v(e)+e-1\) of the leading term.
After summing over the places above \(v\) and dividing by
\([E:L]\), the resulting bound on the discriminant exponent is
\(1+\nu_v(J)\). The first terms have total mass \(o(h(z))\).
The remaining terms contribute at most
\(\log J\le(d+3)\log N=o(h(z))\) by the product formula.
This proves the relative formula. The discriminant tower formula
and the hypothesis on \(\delta_L\) give the other equality.
\end{proof}

For the two simultaneous radicals in the example, \(e_1=2\) and
\(e_2=3\). At any fixed nonzero rational \(x\ne\pm1\), their
degree-six solution fields therefore satisfy
\(\log|\operatorname{disc}(E)|=(14+o(1))n h(x)\) as \(n\to\infty\).

\section{Specialization beyond radical covers}\label{sec:nonab}

We now fix an arbitrary finite cover and vary the power on the
base. There is no commutativity hypothesis. The main obstruction
is the maximal intermediate cover unramified on the multiplicative
group. One can also compute the leading discriminant of each field
in a fibre, even if the fibre splits.

\subsection{A height inequality on the source}

Keep the notation \(h,\delta_L,\sigma_L\) of
Sections~\ref{sec:fldheight} and~\ref{sec:fldrad}. Let \(K\) be a
number field, \(C/K\) smooth, projective, geometrically integral,
and \(\pi:C\to\mathbb P^1\) finite of degree \(d\).
Let \(S\) be a finite Galois-stable set of geometric points of \(C\)
and \(b_S=2g(C)-2+|S|\). At primes of good models define
\(R_{S,L}(P)\) to be the mass, without multiplicity, of primes of
\(L\) at which \(P\in C(L)\setminus S\) reduces into \(S\). Changing
a fixed finite set of primes changes this by \(O(1)\), uniformly in \(L\).

\begin{lemma}\label{lem:logbound}
Assume \eqref{eq:fldabc}. For \(L\supset K\) of bounded absolute
degree, and any \(\varepsilon>0\), one has
\[
 \left(b_S/d-\varepsilon\right) h(\pi(P))
 \le R_{S,L}(P)+\delta_L+O_{\varepsilon,C,\pi,S,[L:\mathbb Q]}(1).
\]
One may use rational \(abc\) alone when \(L=K=\mathbb Q\).
\end{lemma}
\begin{proof}
Take a Belyi function \(\beta\) on the target line, as in
Section~\ref{sec:fldheight}, marking all branch values of \(\pi\),
the images of \(S\), infinity, and all their conjugates.
Set \(f=\beta\circ\pi\), \(l=d\deg\beta\). This is a Belyi map,
so the reduced inverse image of \(0,1,\infty\) is \(S+E\) as
a reduced divisor, with \(\deg E=l-b_S\), by Riemann--Hurwitz.
Work away from these finitely many points, whose heights can
be absorbed in a constant. Outside finitely many primes a
contribution to \(R_L(f(P))\) requires reduction into \(S\) or
\(E\), by the equality of supports on a model.

Move the auxiliary pole divisor away from \(E\). Choose
\(z_0\in K\) outside the finite image of \(S+E\) and put
\(\pi'=1/(\pi-z_0)\), so \(h(\pi'(P))=h(\pi(P))+O(1)\).
For \(\eta>0\), choose positive integers \(a,c\) with
\(\deg E/d<c/a<\deg E/d+\eta\) and
\(cd-a\deg E>2g(C)\). Riemann--Roch supplies a nonzero
\(u\in K(C)\) with
\[
        \operatorname{div}(u)+c(\pi')^*(\infty)-aE\ge0 .
\]
If \(E=0\) there is nothing to estimate. Otherwise, since the poles of \(\pi'\)
are disjoint from \(E\), reduction into \(E\) gives order at least
\(a\) in \(u\) except at a fixed finite set of primes.

To see the bound for \(h(u(P))\), take the characteristic
polynomial of \(u\) over \(K(\pi')\). Its \(i\)-th coefficient
is a polynomial in \(\pi'\) of degree at most \(ic\), since
\(u\) is integral at finite values and every conjugate has pole
order at most \(c\) in the valuation normalized on the base.
The local bound for roots of a monic polynomial, dividing the
\(i\)-th coefficient's logarithmic bound by \(i\), gives
\(h(u(P))\le c h(\pi(P))+O(1)\). Concretely at finite places
the root absolute value is bounded by the largest \(i\)-th root
of the coefficient absolute values, and at infinity twice that
bound suffices. The coefficient constants are units or bounded by
one away from a fixed finite set. The product formula now bounds
the mass of primes meeting \(E\) by \(h(u(P))/a+O(1)\), outside
finitely many zeros and poles.

Consequently
\[
 R_L(f(P))\le R_{S,L}(P)+(\deg E/d+\eta)h(\pi(P))+O_\eta(1).
\]
Apply \eqref{eq:fldabc} with \(r\) large to \(f(P)\), using
\(h(f(P))=(l/d)h(\pi(P))+O(1)\). Moving the error term to
the left costs \(l/(d(r+2))+\eta\), which can be made smaller
than \(\varepsilon\). For rational \(P\), \eqref{eq:p3} implies the
same inequality with an adjusted constant, since the radical
is precisely that of the primitive numerator, denominator and
their difference.
\end{proof}

\subsection{The part of monodromy that must survive}

Let \(Y\to\mathbb P^1_K\) be a connected Galois cover with
group \(G\). Allow a constant field extension and denote the
geometric group by \(G^\circ\triangleleft G\).
Let \(N\triangleleft G\) be generated by all conjugates of
inertia at geometric branch values in
\(\mathbb G_m=\mathbb P^1\setminus\{0,\infty\}\).
Thus \(N\subseteq G^\circ\). For \(t\in L^\times\), \(L\supset K\),
off the branch locus, the absolute Galois group of \(L\) acts
on the geometric fibre. Identifying this torsor with \(G\)
gives a subgroup \(G_{t,L}\) well defined up to conjugacy.
Equivalently it is the group of the specialized splitting field
in this permutation representation.

\begin{theorem}\label{thm:mono}
For a fixed cover and a bound on \([L:\mathbb Q]\), assume
\eqref{eq:fldabc}. There are constants \(c>0,C_0\) such that
\[
      \sigma_L(t)+\delta_L < c h(t)-C_0
        \quad\Longrightarrow\quad N\subseteq G_{t,L}.
\]
In this range \(G_{t,L}\) is precisely the inverse image in
\(G\) of the specialization of \(Y/N\). Each geometric component
of \(Y/N\) is, in suitable coordinates, a power map on the line.
For \(L=K=\mathbb Q\), rational \(abc\) suffices.
\end{theorem}
\begin{proof}
Write \(D_t=G_{t,L}\). The quotient fibre over an unramified
\(t\) has geometric sheets \(G/H\) with \(D_t\) acting by left
multiplication. The equivalences
\[
  gH\in(G/H)^{D_t}
  \ \Longleftrightarrow\
  g^{-1}\gamma g\in H\quad(\gamma\in D_t)
  \ \Longleftrightarrow\
  D_t\subseteq gHg^{-1}
\]
identify the forbidden subgroup inclusions with rational points
on quotient fibres. Indeed an orbit of length one in a finite
\'etale \(L\)-scheme is a factor with residue field \(L\). It is enough to treat the finitely many subgroups \(H\)
not containing \(N\). Every geometric component of \(Y/H\)
ramifies above some point of \(\mathbb G_m\). Indeed, its sheets
are an orbit of \(G^\circ\) on \(G/H\). If it were unramified
there, every such geometric inertia group would fix every sheet
of that orbit. The group generated by these inertia groups,
including all geometric conjugates over all branch values, is
already normal in \(G\), since arithmetic conjugation permutes
the values and the groups. This forces \(N\) into the stabilizer
of a sheet, a conjugate of \(H\), a contradiction.

The component carrying the given \(L\)-point is defined over
its field of constants embedded in \(L\), since the components
are disjoint. Apply Lemma~\ref{lem:logbound} to this component
with \(S=\pi^{-1}\{0,\infty\}_{\rm red}\). Then \(R_{S,L}(P)\)
equals \(\sigma_L(t)\) up to a bounded error and
\begin{equation}\label{eq:boutside}
 b_S=\sum_{\pi(Q)\notin\{0,\infty\}}\bigl(e_Q(\pi)-1\bigr)>0
\end{equation}
by Riemann--Hurwitz. Choose \(c\) to be half the least \(b_S/d\)
among these components. With \(\varepsilon=c\) in the lemma
each forbidden inclusion forces
\[
 c h(t)\le (b_S/d-c)h(t)\le \sigma_L(t)+\delta_L+C_0.
\]
The collection of subgroups and geometric components is finite,
so one constant suffices. Branch values can be excluded by a
further increase of \(C_0\) because their heights are bounded.
Taking \(H=D_t\) proves containment.
For \(N=1\) the assertion is automatic. Finally the image modulo
\(N\) is the specialized group of the quotient by functoriality,
so if \(\rho:G\to G/N\) is the quotient, then
\(\rho^{-1}(\rho(D_t))=D_t N=D_t\).
A connected geometric cover ramified only at zero and infinity
has \(2g-2=-\#S\) with \(\#S\ge2\). Thus \(g=0\) and each of
the two fibres consists of one point. Its rational function is
a constant times a power after moving these points to zero and
infinity. This proves the last geometric assertion.
\end{proof}

\subsection{Power substitutions and an unconditional set of exponents}

For a nonzero algebraic \(x\) which is not a root of unity we have
\(h(x^n)=nh(x)\) and \(\sigma_L(x^n)=\sigma_L(x)\le2h(x)\).
If \(L=K(x)\) has bounded degree then
\(\delta_L\ll 1+h(x)\). Indeed choose a fixed primitive generator
\(\alpha\) of \(K\). Among the first \(1+\binom{[L:\mathbb Q]}2\)
positive integers some \(a\) makes \(\alpha+a x\) a generator,
since each pair of embeddings excludes at most one \(a\).
Now apply the discriminant bound in Corollary~\ref{cor:fldsmall}.
Northcott \cite{Northcott} gives a positive lower bound on \(h(x)\) in bounded
degree off torsion. Thus Theorem~\ref{thm:mono} applies uniformly
for all sufficiently large \(n\). It also applies to \(L=K(P)\),
\(x=F(P)\) for a fixed nonconstant function on a fixed projective
curve and bounded-degree \(P\), since each coordinate of \(P\)
has height \(O(1+h(x))\) by its fixed algebraic relation to \(x\).
For algebraic roots this last estimate follows by the local
polynomial root bound after division by the leading coefficient
and summation. Finitely many vanishing leading coefficients can
be treated separately.

For any finite cover with Galois closure \(Y\), its fibre factors
over \(L\) have degrees equal to the orbit sizes of \(G_{t,L}\)
on its sheets. In particular a transitive \(N\) guarantees an
irreducible fibre in the indicated range. This is equivalent
geometrically to having no nontrivial intermediate power map,
for a geometrically integral source. Indeed the \(N\)-orbits
give the largest such quotient by the two-branch-point argument
above. If this quotient has degree \(k>1\), after a fixed extension
of constants it is \(u\mapsto u^k\), and for \(k\mid n\) the
specialization \(x^n\) splits in this quotient after adjoining
\(\mu_k\). Thus a uniform theorem over all bounded-degree fields
cannot simply forget the quotient. This is closely related to the
pullback condition in U.~Zannier \cite{Zan}, especially the distinction between a
power factor and a ramified cover. Here the variable is the exponent,
and the desired control is simultaneous in the base point.

We prove the unconditional assertion in the notation of
Theorem~\ref{main:uniform}. We use the smooth completion
\(\bar B=\mathbb P^1\) or \(E\), respectively. Over the open
torus the power map has degree \(k\), and on \(E\) multiplication
by \(k\) has degree \(k^2\) and is \'etale
\cite[Ch.~III]{Silverman}. Translation is an automorphism in
both cases.

\begin{theorem}\label{thm:density}
The two divisibilities and the containment of
Theorem~\ref{main:uniform} hold on the asserted sets of exponents,
without a height hypothesis. In fact for every sufficiently large
fixed \(k\), for all sufficiently large \(l\) depending on \(k\),
\[
 t=[kl]x+\gamma \quad\Longrightarrow\quad
 N\subseteq G_{t,K([l]x)}
 \quad\text{for all }[K(x):K]\le D,\quad
 x\notin\Gamma^{\rm div},\quad\gamma\in\Gamma .
\]
\end{theorem}
\begin{proof}
We give the low-degree step explicitly to specify the field of
specialization. The argument for this step is the one underlying
\cite[Corollary~1.2]{Der}.

\paragraph{A point and its image.}
Let \(f:X\to B_0\) be a morphism of degree \(q\) between smooth
projective geometrically integral curves over a number field \(K'\).
If
\begin{equation}\label{eq:der}
 g(X)>qg(B_0)+(q-1)(2D-1),
\end{equation}
there are only finitely many points \(P\) with
\([K'(P):K']\le D\) and \(K'(P)=K'(f(P))\).
To verify this, discard the finite branch fibres. Infinitely many
such closed points of a fixed degree \(j\le D\) would give
pairwise disjoint reduced divisors \(D_i\) of degree \(j\) by summing
their conjugates. Each \(D_i\) meets each geometric fibre of \(f\)
in at most one point, by equality of the two fields.

We show there is a nonconstant function on \(X_{\bar K}\) of degree
at most \(2j\) whose poles all lie on a single \(D_i\).
If two divisor classes agree, use the ratio with divisor
\(D_{i'}-D_i\). Otherwise the classes are distinct. In the image
\(W_j\subseteq\operatorname{Pic}^j(X)\) of the symmetric power, take
the Zariski closure of these classes. On translating by one of
them we are in the Jacobian, whose \(K'\)-points are finitely
generated by Mordell--Weil \cite{Hindry}. Mordell--Lang
\cite{ML} implies that a positive-dimensional component of this
closure is a translate of an abelian subvariety. Indeed the
intersection of the closure with the finitely generated group is
a finite union of cosets, and the closure of each subgroup is an
algebraic subgroup. Choose such a component \(T\) containing a dense
subset of our classes and take \([D_i]\in T\).
The subset of \(T\) represented by some effective divisor meeting
\(D_i\) is closed, since for each point \(P\) of \(D_i\) it uses
the proper image \(P+W_{j-1}\), with \(W_0=\{0\}\).
If any \([D_{i'}]\in T\), \(i'\ne i\), admits a second effective
representative, its difference with \(D_{i'}\) gives the desired
function, now with poles on \(D_{i'}\). Otherwise the closed
subset is proper by disjointness of the \(D_{i'}\).
Choose a class \(z\in T\) outside this subset and its reflection
under \(z\mapsto2[D_i]-z\), an automorphism of \(T\).
Effective representatives of the two reflected classes sum to
a divisor disjoint from \(D_i\) and linearly equivalent to \(2D_i\).
Their sum minus \(2D_i\) is the divisor of the desired function \(u\).
This is the symmetric-power argument of Frey \cite{Frey}
with control of the pole support.

The map \((f,u)\) is birational onto its image. Otherwise the map
from \(X\) to the normalization of the image has degree at least
two. Above the image of a pole it is unramified because \(f\) is,
so at least two distinct poles lie over the same point of \(B_0\),
a contradiction. If \(s=\deg u\), the image in
\(B_0\times\mathbb P^1\) has numerical class \(qH+sV\) for
\(H=B_0\times\{*\}\), \(V=\{*\}\times\mathbb P^1\).
Indeed a divisor on this product is linearly equivalent to a
multiple of \(H\) plus a pullback from \(B_0\), by restriction
to the generic projective line and removal of a principal divisor.
Here \(H^2=V^2=0\), \(H\cdot V=1\), and the canonical divisor has
class \(-2H+(2g(B_0)-2)V\). Adjunction \cite[Ch.~V, \S1]{Hart}
bounds the genus of the normalization by
\[
 1+\tfrac12\bigl(2qs+q(2g(B_0)-2)-2s\bigr)
 =qg(B_0)+(q-1)(s-1).
\]
This contradicts \eqref{eq:der} because \(s\le2D\).

\paragraph{The fixed pullbacks.}
For each \(H\le G\) missing \(N\), every geometric component
\(C'\) of \(Y/H\) ramifies over \(B\), by the inertia argument
in Theorem~\ref{thm:mono}. This argument is independent of
\eqref{eq:fldabc} and applies on the elliptic base with all
inertias. Write \(d'\) for its degree and \(b'>0\) for the
sum of the ramification contributions above \(B\).
Take the normalized pullback by \(w\mapsto[k]w+\beta\), where
\(\beta\in B(K)\). For any geometric component \(X\) with
projection degree \(q\le d'\) to the \(w\)-curve, its degree \(a\)
over \(C'\) satisfies
\[
 a d'=q k\quad(B=\mathbb G_m),\qquad
 a d'=q k^2\quad(B=E).
\]
In the first case let \(S'\) be the reduced fibres on \(C'\) over
zero and infinity. Riemann--Hurwitz gives
\(2g(C')-2+\# S'=b'\). The map \(X\to C'\) is unramified off
\(S'\). Over each \(Q\in S'\) the entire pullback has
\(\gcd(k,e_Q)\le e_Q\) branches by Lemma~\ref{lem:local},
where \(e_Q\) is the ramification index on \(C'\). Thus
\[
 2g(X)-2\ge a b'-2d'\ge k b'/d'-2d'.
\]
In the elliptic case \(2g(C')-2=b'\), and \'etaleness gives
\(2g(X)-2=a b'\ge k^2 b'/d'\).
In particular \eqref{eq:der} holds for \(B_0=\bar B\) once
\(k\) is sufficiently large, uniformly in the translation.
For example, it suffices in either case to require
\[
 k>\max_{C'}\frac{d'}{b'}
       \left(2d'+2\bigl(d'+(d'-1)(2D-1)\bigr)\right).
\]
If no subgroup misses \(N\), the group assertion is automatic.

Fix such a \(k\). Since \(\Gamma/k\Gamma\) is finite, write
\(\gamma=[k]\alpha+\beta\), with \(\alpha\in\Gamma\) and
\(\beta\) in a fixed finite set. Then
\[
 w=[l]x+\alpha,\qquad t=[k]w+\beta,\qquad K(w)=K([l]x).
\]
Either \(t\) is a branch value, in which case \(w\) belongs to a
fixed finite set, or a failure of containment over \(K(w)\)
gives a \(K(w)\)-point on some quotient \(Y/H\) above \(t\).
This follows by taking \(H\) equal to the specialized subgroup and
using the coset criterion from Theorem~\ref{thm:mono}.
The point lifts to the pullback above \(w\) because the fibre is
unramified. Over a finite extension \(K'\) defining the components,
it lies on one of the curves \(X\) and generates precisely
\(K'(w)\), of degree at most \(D\) over \(K'\).
By \eqref{eq:der} there are only finitely many possible \(w\),
since the quotients, components and representatives \(\beta\)
are finite in number.

\paragraph{Removing the finite list.}
For a fixed \(w\) in the list write \(\alpha=[l]\alpha_0+\alpha_1\)
using a fixed set of generators of \(\Gamma\), reducing each
integer coefficient to \([0,l-1]\). Then
\([l](x+\alpha_0)=w-\alpha_1\). On the torus use the logarithmic
height \(h\), and on \(E\) use \(\widehat h^{1/2}\), the square
root of the canonical height. Denote either function by \(h_B\).
Both are subadditive, scale by \(l\) under \([l]\), and have
Northcott finiteness in bounded degree \cite{Northcott,Silverman}.
For the elliptic case these facts follow from the canonical height
pairing and comparison with the abscissa height. Thus
\[
 h_B(x+\alpha_0)\le l^{-1} h_B(w)+
                 \sum_{b\text{ a chosen generator}}h_B(b).
\]
Only finitely many \(x+\alpha_0\) occur. If the same value occurred
for distinct \(l,l'\), its multiple by \(l-l'\) would lie in
\(\Gamma\), contradicting \(x\notin\Gamma^{\rm div}\).
This proves the assertion for fixed \(k\).

\paragraph{Index loss and density.}
If \(K\subseteq M\subseteq L\) and \(N\subseteq G_{t,M}\),
take compatible specialization groups. Since \(N\) is normal,
\[
 [N:N\cap G_{t,L}]=[N G_{t,L}:G_{t,L}]
 \mid [G_{t,M}:G_{t,L}]\mid[L:M].
\]
The last divisibility follows by taking the inverse image of
\(G_{t,L}\) in the absolute Galois group of \(M\), which contains
the subgroup fixing \(L\). Use \(M=K(w)\) for the first
divisibility in Theorem~\ref{main:uniform}. The set
\(\mathcal A_D\) of exponents satisfying that assertion and branch
avoidance misses only finitely many multiples of every sufficiently
large fixed \(k\). Its complement has upper density at most
\(\prod_{q\in Q}(1-1/q)\) for any finite set \(Q\) of sufficiently
large primes by the Chinese remainder theorem. Divergence of the
sum of prime reciprocals proves density one.

For the second assertion let \(R\) be the least common multiple of
the orders of torsion points of \(B\) of degree at most \(D^2\)
over \(K\), finite by Northcott. If \((l,R)=1\), then
\(K([l]x)=K(x)\). Indeed distinct conjugates with equal multiples
would differ by nonzero \(l\)-torsion defined over their compositum,
of degree at most \(D^2\). Let \(s(n)\) be the part of \(n\)
supported on the prime divisors of \(R\). On each stratum
\(s(n)=s\), take \(k=s q\) for any sufficiently large fixed prime
\(q\nmid R\). Every multiple of \(q\) on this stratum has
\((n/k,R)=1\), so only finitely many such multiples can fail
containment over \(K(x)\). The same prime-product argument makes
the failing subset of each stratum have upper density zero.
To pass to all strata, those with some \(v_p(n)\ge A\) for
\(p\mid R\) have upper density at most \(\sum_{p\mid R}p^{-A}\).
The remaining strata are finite in number. Letting \(A\) grow
proves density one for the set \(\mathcal B_D\) giving containment
over \(K(x)\). The index calculation with \(M=K(x)\) finishes the
proof. For \(D=1\) the first divisibility already gives containment.
\end{proof}

The distinction between the two sets matters. For example on the
torus, \(x=\sqrt2\) and even \(l\) give \(\mathbb Q(x^l)=\mathbb Q\)
although \(x\) has degree two. On each fixed stratum the proof
also shows that only finitely many multiples of each sufficiently
large \(k=sq\), with \(q\) prime to \(R\), can fail.

\begin{corollary}\label{cor:smooth}
For exponents supported on any fixed finite set of primes, all
sufficiently large exponents belong to \(\mathcal A_D\).
In particular all give containment over \(K\) for bases in \(K\).
\end{corollary}
\begin{proof}
Choose a sufficiently high fixed power of each allowed prime.
Every large integer supported on these primes is divisible by
at least one selected power since otherwise all valuations are
bounded. The union of their finite exceptional sets is finite.
\end{proof}

\subsection{All large exponents and elliptic bases}
The same reduction modulo a finitely generated group controls
the discriminant of the field of definition.

\begin{proposition}\label{prop:ell}
Under \eqref{eq:fldabc}, in Theorem~\ref{main:uniform} all sufficiently
large exponents give containment over \(K(x)\). On the torus for
\(K(x)=K=\mathbb Q\), \eqref{eq:p3} suffices. On an elliptic curve
for \(x\in E(K)\) the conclusion holds without either hypothesis.
\end{proposition}
\begin{proof}
Write \(\gamma=[n]\alpha+\beta\) with generator coefficients
of \(\beta\) between zero and \(n-1\), and put \(z=x+\alpha\).
Let \(L=K(z)=K(x)\). In the notation of Theorem~\ref{thm:density},
\[
 h_B(z)\le n^{-1}h_B(t)+O_\Gamma(1),\qquad
 h_B(t)\longrightarrow\infty
\]
uniformly in the allowed data. In fact bounded \(h_B(t)\) would
leave finitely many \((t,z)\) by Northcott. Repetition for two
different exponents would imply \(z\in\Gamma^{\rm div}\).
This also excludes all branch points eventually.
On the torus,
\[
 \delta_L\ll 1+h(z)\ll 1+h(t)/n,\qquad
 \sigma_L(t)\le 2h(z)+O_\Gamma(1)
\]
by the generator estimate above and the finite set of primes
in the generators of \(\Gamma\). Apply Theorem~\ref{thm:mono}.

On \(E\) each geometric component of a quotient missing \(N\) has
genus at least two by ramification and Riemann--Hurwitz. For
\(L=K\), Faltings \cite{Faltings} makes the images of their
rational points finite, giving the unconditional assertion.
For varying \(L\), write \(a\) for the elliptic abscissa. Then
\(h(a(t))=2\widehat h(t)+O(1)\) and
\[
 \delta_L\ll1+\widehat h(z)\ll 1+\widehat h(t)/n^2.
\]
Indeed the Weierstrass equation in short form bounds the height
of the ordinate by \(3h(a(z))/2+O(1)\). A primitive generator
can be taken as an integer linear combination of the two coordinates
and a generator of \(K\), with coefficients bounded in terms of the
degree. Each pair of embeddings excludes one hyperplane, and on
a grid of side length greater than the number of pairs their union
cannot fill the grid. Now use the discriminant estimate proved in
Corollary~\ref{cor:fldsmall}. Apply Lemma~\ref{lem:logbound} on
each ramified component with \(S=\varnothing\) and projection
given by composition with \(a\). A forbidden point would force
\(c h(a(t))\le\delta_L+O(1)\) for some fixed \(c>0\), impossible
as \(n\to\infty\). This proves Theorem~\ref{main:uniform}.
\end{proof}

For elliptic bases the residual quotient is geometrically an
isogeny after choice of origins. Each component is unramified and
thus has genus one. A morphism between elliptic curves preserving
the origins is a homomorphism \cite[Ch.~III]{Silverman}.

\subsection{Discriminants of the separate field factors}

A second consequence of the height inequality is a statement
about all factors at once. The ramification on the open torus
determines the leading term of each discriminant.

\begin{theorem}\label{thm:disc}
Let \(\pi:C\to\mathbb P^1_K\) be fixed, finite of degree \(d\),
with \(C\) smooth projective and geometrically integral. Put
\(S=\pi^{-1}\{0,\infty\}_{\rm red}\).
Assume \eqref{eq:fldabc}. As \(h(t)\to\infty\) in fields
\(L\supset K\) of bounded absolute degree with
\(\sigma_L(t)+\delta_L=o(h(t))\), every field factor \(F\) of
the fibre satisfies, uniformly,
\[
   \frac{\log|\operatorname{disc} F|}{[F:\mathbb Q] h(t)}
   =\frac{2g(C)-2+|S|}{d}+o(1).
\]
\end{theorem}
\begin{proof}
We may omit the finitely many branch values. Write the fibre as
\(\prod_i F_i\), \(d_i=[F_i:L]\), \(\sum_i d_i=d\).
The factor \(F_i\) gives a point \(P_i\in C(F_i)\) over \(t\).
For a finite prime \(v\) of \(L\), write \(e_{w/v}\), \(f_{w/v}\)
for the ramification index and residue degree of \(w\mid v\).
The local degree identity gives
\[
 \sum_{w\mid v}\lambda_w
 =\lambda_v\frac{\sum_{w\mid v} f_{w/v}}{d_i}
 \le\lambda_v,\qquad
 \sum_{w\mid v} e_{w/v} f_{w/v}=d_i.
\]
Outside a fixed finite set, reduction of \(P_i\) into \(S\)
is equivalent to nonunit reduction of \(t\) at \(w\).
Thus \(R_{S,F_i}(P_i)\le\sigma_L(t)+O(1)\).
Apply Lemma~\ref{lem:logbound} over \(F_i\) with any
\(\varepsilon>0\). All degrees are bounded, hence
\[
 \frac{\delta_{F_i}}{h(t)}
 \ge\frac{b_S}{d}-\varepsilon
    -\frac{\sigma_L(t)+O_\varepsilon(1)}{h(t)} .
\]
Letting \(\varepsilon\) decrease proves a uniform lower bound
\(b_S/d-o(1)\) for each normalized discriminant ratio.
We give a matching upper bound for the weighted average.

The finite flat algebra \(\pi_*\mathcal O_C\) on the base has
discriminant divisor (determinant of the trace pairing)
\[
              B=\sum_Q(e_Q-1)[\pi(Q)]
\]
over the algebraic closure. Indeed, on completed local rings in
characteristic zero a branch of order \(e\) has equation \(u^e=z\)
after extracting a unit, giving discriminant a unit times
\(z^{e-1}\). Sum over the branches. Spread out the finite flat
algebra, trace pairing and divisor equality, excluding finitely
many primes of \(K\). At any remaining prime \(v\) the fibre
of this algebra on the integral section \(t\) is an order in
\(\prod_i F_i\) locally. Its discriminant exponent dominates the
sum of the maximal-order discriminant exponents. In fact if
\(M_v\) expresses an order basis in a basis of the product of
local maximal orders, the trace matrices satisfy
\[
  T_{\rm ord}=M_v^{\mathsf T}T_{\rm max}M_v,\qquad
  \nu_v(\det T_{\rm ord})=
    2\nu_v(\det M_v)+\sum_i\nu_v(\mathfrak d_{F_i/L}).
\]
The first term is nonnegative because order elements are integral.

Write \(B^*\) for the part away from \(0,\infty\).
Its degree is \(b_S\). At places where \(t\) is a unit the
sum of the resulting local intersection multiplicities with
\(B^*\), weighted by \(\lambda_v\), is at most
\(b_Sh(t)+O(1)\). This is \eqref{eq:fldmass} for a fixed
homogeneous equation of the effective divisor over \(K\), with
the fixed coefficient heights absorbed in the constant.
At places of nonunit \(t\) and at excluded primes use instead
the local different bound proved in Section~\ref{sec:flddiscr}.
All ramification indices are at most \(d\) and divide \(d!\),
so at such a prime \(v\) the sum of the exponents is at most
\[
 \sum_i\sum_{w\mid v} f_{w/v} e_{w/v}
    (1+\nu_v(d!))=d(1+\nu_v(d!)).
\]
For the union of the excluded primes and the support of \(t\),
the mass of the constant part is at most
\(d(\sigma_L(t)+\sum_{q\in\mathcal B}\log q)\), where \(\mathcal B\)
is the fixed set of excluded rational residue characteristics.
The other part costs at most \(d\log(d!)\) by the product formula.
Consequently
\[
 \sum_i\frac{d_i}{d}\delta_{F_i}
  =\delta_L+\frac{\sum_i\log\operatorname{Norm}_{L/\mathbb Q}
                          \mathfrak d_{F_i/L}}{d[L:\mathbb Q]}
  \le\frac{b_S}{d}h(t)+o(h(t)).
\]
To pass to individual factors set \(r_i=\delta_{F_i}/h(t)\),
\(w_i=d_i/d\) and \(b=b_S/d\). For any \(\eta>0\), eventually
\(r_i\ge b-\eta\) for every \(i\) and \(\sum_iw_ir_i\le b+\eta\).
Subtracting the bounds for the other factors gives
\[
  w_i r_i \le b+\eta-(1-w_i)(b-\eta)
             =w_i b+(2-w_i)\eta .
\]
As \(w_i\ge1/d\), this implies \(r_i\le b+(2d-1)\eta\), uniformly
even if the decomposition type varies. This proves the limit and
also Theorem~\ref{main:disc}, since \eqref{eq:boutside} identifies
\(b_S=b_*\) by the same ramification computation, including when
the sum is zero. The estimates in Proposition~\ref{prop:ell}
verify the height and support conditions for \(t=\gamma x^n\).
\end{proof}

\subsection{Examples with symmetric monodromy}
For an integer \(d\ge3\) consider \(\pi(z)=z^d-z\).
Its \(d-1\) critical points satisfy \(z^{d-1}=1/d\).
They are simple with distinct nonzero values
\(-(d-1)z/d\). Thus inertia at each finite branch value is a
transposition. These transpositions generate the geometric group,
since their product in an appropriate order inverts the inertia
generator at infinity. The action is transitive by connectedness.
The relation among these inertia generators is obtained
by taking disjoint paths from a base point to small circles
around the punctures on the complex sphere. The product of these
loops in boundary order is null-homotopic, and they generate
the fundamental group. A transitive group generated by transpositions is symmetric, as
the graph of the transpositions is connected.
Along a path, conjugating successive edge swaps gives the swap
of the endpoints. These swaps generate the symmetric group. Thus
\(N=G^\circ=G=S_d\). The preceding theorems imply the following.

\begin{corollary}\label{cor:Sn}
For fixed \(d\ge3\), for a density-one set of \(n\), the polynomial
\[
                        Z^d-Z-x^n
\]
has group \(S_d\) for every \(x\in\mathbb Q^\times\setminus\{\pm1\}\).
The assertion holds for all sufficiently large \(n\) under rational
\(abc\). For each \(D\), on a density-one set of \(n\) the full group
occurs over \(\mathbb Q(x)\) for every nontorsion \(x\) of
degree at most \(D\). Over any \(L\supseteq\mathbb Q(x)\) of
absolute degree at most \(D\) the polynomial remains irreducible
if \([L:\mathbb Q(x)]<d\).
Under \eqref{eq:fldabc}, for bounded-degree nontorsion \(x\)
over \(L=\mathbb Q(x)\), all sufficiently large \(n\) give the
full group and every root \(z\) satisfies
\[
             \delta_{L(z)}=\bigl(1-1/d+o(1)\bigr)n h(x).
\]
\end{corollary}
\begin{proof}
Use Theorems~\ref{thm:mono}, \ref{thm:density} and~\ref{thm:disc}
with \(b_S=d-1\). For irreducibility it suffices to avoid
intransitive subgroups. Each preserves a proper nonempty subset
of size \(j\), so its index is at least \(\binom dj\ge d\).
\end{proof}

The smooth model of \(x^n=z^d-z\) has genus
\[
           \frac{(n-1)(d-1)-\gcd(n,d)+1}{2}
\]
by the \(d\) simple zeros and the pole of order \(d\).
For the good exponents of Corollary~\ref{cor:Sn}, its rational
affine points have \(x=0\) and \(z=0,1\), with \(z=-1\)
also allowed for odd \(d\). Indeed \(x=\pm1\) would require
an integer root of a monic polynomial and \(z^d-z\) is even
on integers. At infinity the leading unit is one, giving
\(\gcd(2,n,d)\) rational branches by \eqref{eq:p1}. This is a family
of nonabelian projections with the full rational locus determined.
Proposition~\ref{prop:triroot} below gives the point assertion
for every \(n/\gcd(n,d)\ge3\), even when \(3\le d\le5\).
Its proof only needs \(r\ge1\). For \(d\ge6\),
Theorem~\ref{main:tri} gives the group for all sufficiently large
exponents over the rationals unconditionally.

Several distinct covers can be treated together. Replace the right
side \(x^n\) by \(c_i x^n\) in finitely many such equations of
degrees \(d_i\), choosing fixed nonzero rational \(c_i\) so that
their finite branch sets in \(t=x^n\) are disjoint. Each choice
avoids only finitely many ratios, those of two nonzero critical
values of the corresponding unscaled maps. A loop around one finite branch
value acts on exactly one factor. For each factor these loops
generate its full group, so the joint group and \(N\) are the
direct product. The same conclusions for the group hold jointly.

\subsection{Hyperelliptic pullbacks of fixed square classes}\label{sec:hypapp}
An arbitrary fixed rational function can have multiple zeros and poles.
The square class, including its leading unit at each exceptional value,
determines the smooth fibres. We give the details because the affine
equation by itself can give a wrong count at a singularity.

\begin{proof}[Proof of Theorem~\ref{main:hyp}]
At a geometric point \(a\) of the open torus the map \(x\mapsto x^n\)
is unramified and has \(n\) distinct inverse images over each value.
Hence there are \(nr\) odd orders on the torus. Such an order rules
out a square in \(\bar K(x)\), so the double cover is geometrically
integral. The two other orders are \(n\operatorname{ord}_j(f)\)
at \(j=0,\infty\). By Lemma~\ref{lem:local} exactly the odd orders
ramify and each contributes one. Riemann--Hurwitz gives
\[
 2g(C_n)-2=-4+nr+(n\bmod 2)(\epsilon_0+\epsilon_\infty).
\]
In particular the genera tend to infinity on each parity class.

For \(C_1\) the Galois group has order two. Inertia at one
point of odd order on the torus generates it, so \(N=G\). The pullback
of \(C_1\) on the torus by \(x\mapsto x^n\) is smooth because its
map to \(C_1\) is \'etale. It has the indicated function field and
therefore agrees there with the normalization. Thus the fibre at a
nontorsion \(x\in K^\times\) identifies with the fibre of \(C_1\)
at \(x^n\). For all exponents in Theorem~\ref{main:uniform} this
is unramified with group of order two, acting transitively on two
points. Neither point is rational. With \(\Gamma\) trivial and
\(n\in\mathcal B_D\), the argument applies over \(K(a)\) to every
nontorsion \(a\) of degree at most \(D\), since the same specialized
group acts transitively there. The \'etale fibre is a single point
of degree two over \(K(a)\). Thus for each even \(j\le D\) all the
nonexceptional points of degree \(j\) are obtained by taking the
whole fibres over nontorsion points of degree \(j/2\), and for odd
\(j\) there are none. The other abscissas of degree at most \(D\)
are a finite list, handled over their residue fields by the rule
below. The same argument with the
conditional part gives the all-large assertion. Independently, if
\(g(C_1)\ge2\), Faltings \cite{Faltings} makes the heights of the
projections of \(C_1(K)\) bounded by some \(M\ge0\).
Northcott \cite{Northcott} provides \(\eta_K>0\) such that
\(h(x)\ge\eta_K\) for every nontorsion \(x\in K^\times\).
Hence \(n\eta_K\le h(x^n)\le M\) would force \(n\le M/\eta_K\).

It remains to determine the points in the disjoint union. Write
\(\nu_b=\operatorname{ord}_b f\) and \(c_b\) for the leading
coefficient in the parameter \(T-b\), or \(1/T\) at infinity.
For each indicated \(a\) let \(s_a\) and \(v_a\) be the order and
leading coefficient of \(f(x^n)\) there. Direct substitution gives
\[
 (s_a,v_a)=
 \begin{cases}
 (n\nu_a,c_a),&a=0,\infty,\\
 (\nu_b,c_b(na^{n-1})^{\nu_b}),&a\in\mu(K),\ b=a^n.
 \end{cases}
\]
The second line uses the first derivative of \(x^n\) at \(a\),
which is nonzero. It holds also for negative orders. Lemma~\ref{lem:local}
gives one rational point for odd \(s_a\). For even \(s_a\) it gives
two if \(v_a\) is a square in \(K\) and zero otherwise. At a root
of unity with even \(s_a\), the derivative factor is already a square.
Since \(-1\in\mu(K)\), the class of \(n\bmod|\mu(K)|\) fixes
both the parity and every \(a^n\). This proves the periodic count
and the bound after summing over \(|\mu(K)|+2\) fibres.
\end{proof}

For example, take \(K=\mathbb Q\) and \(f(T)=T+1\). On the good
set of exponents, \(y^2=x^n+1\) has precisely four rational points
on its smooth projective model. There are two at zero and none
at one. For odd \(n\) there is one at \(-1\) and one at infinity.
For even \(n\) both remaining points lie at infinity. No enumeration
of the exceptional exponents is implicit in this argument.

\subsection{Which part of inertia can be lost?}

The divisibility in Theorem~\ref{thm:density} leaves room for
nonabelian subgroups of small index. Over the field of the base point
the possibilities are more restricted. Let \(s=1\) for the torus
and \(s=2\) for an elliptic curve.

\begin{theorem}\label{thm:abelloss}
Fix \(k\ge1\) such that each component of every pullback in the
fixed-pullback step of Theorem~\ref{thm:density} satisfies
\eqref{eq:der}, with \(B_0=\bar B\). It suffices to test one
representative of each element of \(\Gamma/k\Gamma\).
For \(n=kl\) with \(l\) sufficiently large, uniformly in the data
of Theorem~\ref{main:uniform}, put \(J=N\cap G_{t,K(x)}\). Then
\[
 [N,N]\subseteq J,\qquad
 N/J\ \text{is a quotient of }(\mathbb Z/l\mathbb Z)^s,\qquad
 |N/J|\mid [K(x):K([l]x)] .
\]
In particular \(N\) survives if it is perfect or if
\(\gcd(|N^{\rm ab}|,l,[K(x):K])=1\), where \(N^{\rm ab}=N/[N,N]\).
If the commutator subgroup acts transitively on the sheets of a
given cover, its fibre over \(K(x)\) is irreducible.
\end{theorem}
\begin{proof}
Changing a representative translates the source of the pullback.
The genus condition is exactly what the fixed-pullback argument
uses. It gives containment over \(K([l]x)\) and the displayed
divisibility by the same index argument.

Let \(R\) be a common multiple of the orders of all torsion points
in \(B\) of degree at most \(D^2\) over \(K\). It exists by
Northcott finiteness. Enlarge \(K\) to \(K'=K(B[R])\) and put
\(M=K'([l]x)\), \(L=K'(x)\). The same proof gives \(N\subseteq
G_{t,M}\). Indeed a failure over \(M\) gives an \(M\)-point of
an original quotient \(Y/H\) by the coset criterion. Passing to
the fixed field defining its geometric components merely replaces
\(K'\) by a further fixed extension in the finiteness argument.

For every \(M\)-embedding \(\sigma\) of \(L\) the difference
\(\sigma x-x\) belongs to \(B[l]\) and has degree at most \(D^2\)
over \(K\), since it is defined over \(K(x,\sigma x)\). Thus
\(\sigma x-x\in B(K')\), so \(L/M\) is Galois. The map
\(\sigma\mapsto\sigma x-x\) embeds its group into
\(B[l]\simeq(\mathbb Z/l\mathbb Z)^s\), because the differences
are fixed over \(M\). The group \(G_{t,L}\) is normal in \(G_{t,M}\)
and their quotient is an image of \(\operatorname{Gal}(L/M)\).
Consequently \(N/(N\cap G_{t,L})\) is a subgroup of that image.
It is abelian, killed by \(l\) and generated by at most \(s\)
elements by the structure theorem for finite abelian groups.
Since \(N\cap G_{t,L}\subseteq J\), we obtain \([N,N]\subseteq J\)
and \(J\) is normal in \(N\). The remaining assertions follow by
passing to the quotient and taking orbit sizes.
\end{proof}

For \(k=1\) the test only involves the original quotients. In a
geometrically connected double cover \(y^2=f(t)\) of genus at
least \(2D\), the only proper quotient test is the source itself.
It passes by \eqref{eq:der}. Thus for all sufficiently large \(n\)
the fibre at \(t=\gamma x^n\) is irreducible whenever
\(x\notin\Gamma^{\rm div}\) has odd degree at most \(D\) over \(K\).
Indeed \(N\) has order two and the index divides an odd integer.
This assertion requires no height hypothesis. More directly, the
only possible exceptions for points of degree at most \(D\) with
the same field as their image on the original curve form a finite
list by \eqref{eq:der}. Even degrees can give full conjugate pairs.

\subsection{An effective exponent bound over number fields}

The following conversion of height constants into an exponent
bound avoids an ineffective minimum over translates of \(\Gamma\).
Use \(h_B\) from Theorem~\ref{thm:density}. For a generating list
\(b_1,\ldots,b_v\) of \(\Gamma\), take \(A\ge\sum_i h_B(b_i)\)
and an integer \(M\ge1\) bounding the number of points of degree
at most \(D\) over \(K\) with \(h_B\le A+1\).

\begin{lemma}\label{lem:scale}
In Theorem~\ref{main:uniform} one has \(h_B(t)>n/M\).
\end{lemma}
\begin{proof}
Write \(\gamma=\sum_i[m_i]b_i\) with integral \(m_i\). The points
\[
 z_j=[j]x+\sum_i[\lfloor jm_i/n\rfloor]b_i,\quad 0\le j\le M,
\]
are distinct, since equality of two would put \(x\) in the division
hull. They lie in \(B(K(x))\). Multiplying by \(n\) and expressing
\([n]x\) as \(t-\gamma\) gives \(h_B(z_j)\le jh_B(t)/n+A\).
If \(h_B(t)\le n/M\), this gives \(M+1\) points in a set of
size at most \(M\).
\end{proof}

\begin{proposition}\label{prop:expbound}
Assume \eqref{eq:fldabc}. Use \(z=x+\alpha\) as in
Proposition~\ref{prop:ell} and \(\kappa=1\) on the torus,
\(\kappa=2\) on \(E\). One can compute \(c>0\), \(U,V\ge0\)
from the fixed data such that any branch specialization or failure
of containment over \(K(x)\) satisfies
\[
 c h_B(t)^\kappa\le U+V h_B(z)^\kappa .
\]
Every such failure, including branch specializations, has
\[
 n^\kappa\le
 \max\left\{\frac{2^\kappa V}{c},
       \frac{2M^\kappa}{c}\big(U+2^{\kappa-1}V A^\kappa\big)\right\}.
\]
\end{proposition}
\begin{proof}
On the torus apply Lemma~\ref{lem:logbound} to each geometric
quotient component missing \(N\), with the boundary as marked set.
The coefficient before the loss \(\varepsilon\) is \(b'/d'>0\)
in the notation of Theorem~\ref{thm:density}. The boundary costs
at most \(\sigma_{K(x)}(t)\) plus a fixed constant. On \(E\) use
the abscissa projection as in Proposition~\ref{prop:ell}, with
positive coefficient \((2g(C')-2)/(2d')\) before the loss.
Choose half of each coefficient as loss. Extension to a fixed
field defining the components costs a bounded amount in normalized
discriminant. Indeed take an integral primitive generator of the
fixed extension. Its new minimal polynomial divides the old
monic polynomial over the enlarged integer ring. Its derivative
at the generator therefore divides the old derivative there,
and the relative different divides the new derivative by the
monogenic order bound \cite[Ch.~III]{Serre}. Taking normalized
norms proves the claim. Extension of the field cannot increase the normalized mass of an extended set of primes.
The discriminant and support estimates of Proposition~\ref{prop:ell}
now give the first inequality after enlarging \(U\) for branch
values. If no quotient is required, only the finite branch list
enters and one may take \(c=1,V=0\).

For clarity, the constants can be bounded from equations.
A marked Belyi map can be found by the construction in
\cite{KH} or by enumeration with a test on its critical values.
The auxiliary function in Lemma~\ref{lem:logbound} can likewise
be found by testing its divisor. For a fixed rational function
on the line, the upper height bound comes from the coefficient
sums of a homogeneous pair. For the lower bound express powers
of each coordinate in the ideal of the pair by homogeneous
B\'ezout identities and apply the same local estimates. These
identities also bound the comparison of canonical and ordinary
heights by summing the geometric series for duplication on
the abscissa line \cite[Ch.~VIII]{Silverman}. Thus one can bound
\(M\) by counting integral minimal polynomials of degree at most
\(D[K:\mathbb Q]\) and bounded coefficients, with at most two
ordinates per abscissa and the point at infinity on \(E\).
Indeed a polynomial of degree \(a\) for height at most \(H\)
has primitive coefficients at most \(2^a\exp(aH)\).
The exceptional reductions in the proof of the height lemma may
be overestimated by clearing denominators in the defining equations,
the smoothness tests and the divisor identities. More explicitly,
use finite affine charts and clear denominators in ideal membership
certificates for the required vanishings, including the order
\(a\) vanishing along \(E\) in that lemma, and for the empty
intersections of disjoint supports. The finite exceptional values
have computable height bounds by elimination. All remaining
constants come from the monic polynomial estimate there,
the primitive generators in Proposition~\ref{prop:ell} and
\eqref{eq:fldabc} in finitely many degrees.

Finally \(h_B(z)\le h_B(t)/n+A\). If \(n^\kappa>2^\kappa V/c\),
the inequality \((a+b)^\kappa\le 2^{\kappa-1}(a^\kappa+b^\kappa)\)
absorbs at most half the left side. Lemma~\ref{lem:scale} gives
the second bound in the maximum.
\end{proof}

\section{Cyclotomic covers in the Fermat descent}\label{sec:fermat}

The auxiliary curves for the signature \((2,3,3n)\) in
\cite[\S2]{F3} illustrate two different questions. The degree of
a cover concerns its generic point. For a specified algebraic
abscissa the degree can fall, even if the abscissa does not arise
from a primitive solution of \(x^2+y^3=z^{3n}\). We first compute
the geometric degree, then give a condition on the indices under
which every nonexceptional specialization of bounded degree has
that full degree. The second assertion uses \eqref{eq:fldabc}.

\subsection{The two signs and their geometric degree}

For odd \(n\ge11\) put \(d_n=(n-1)/2\), \(\zeta=\exp(2\pi i/n)\),
\(r_j=\zeta^j+\zeta^{-j}\), \(c_{n,+}=1\) and \(c_{n,-}=n\). Set
\[
 f_{n,\pm}(X)=\prod_{j=1}^{d_n}\left(X+\frac{3}{2\pm r_j}\right),
 \qquad G_n(V)=1+V+\cdots+V^{n-1}.
\]
Galois conjugation permutes the unordered pairs of inverse
nonidentity \(n\)-th roots. Two such roots give the same trace
precisely when they are equal or inverse, by their quadratic
equation. Thus \(f_{n,\pm}\) are squarefree and rational.
The two signs have disjoint root sets since the negative of an
odd-order root has even order. Denote by \(C_{n,\pm}\) the smooth
projective models of \(Y^2=f_{n,\pm}(X)\). The \(d_n\) finite
branch points and the additional branch point at infinity for
odd \(d_n\) give genus \(\lfloor(d_n-1)/2\rfloor\).

For \(X\ne0,\infty\) choose \(u+u^{-1}=2+3/X\). Then
\(X=3u/(u-1)^2\) and
\begin{equation}\label{eq:3p}
 c_{n,\pm}(u-1)^{n-1} f_{n,\pm}(X)=3^{d_n}G_n(\mp u).
\end{equation}
Indeed the factor indexed by \(j\) becomes
\(3(u^2\pm r_j u+1)/((u-1)^2(2\pm r_j))\).
Pairing inverse roots gives the geometric sum and, at \(u=1\),
the denominator products \(G_n(-1)=1,\ G_n(1)=n\).
We call \(0,\infty\) and the values with \(u\) a root of unity
exceptional. This definition is independent of \(n\) and of the
choice between \(u\) and \(u^{-1}\).

The degree calculation of \cite[Theorem~3.1]{F3} also detects
the minimum degree of a pencil, as follows.

\begin{proposition}\label{prop:fergon}
Over a characteristic-zero field take distinct pairs \((n_i,\sigma_i)\)
of the above indices and signs, integers \(N_i\ge2\) and nonzero
constants \(A_i\). The normalized fibre product of
\(Y_i^{N_i}=A_i f_{n_i,\sigma_i}(X)\) is geometrically integral
of degree \(M=\prod_i N_i\) over the line. If
\(\varphi(n_i)\ge4N_i\) for every \(i\), where \(\varphi\) is
Euler's totient, its geometric gonality is \(M\). If all inequalities
are strict, every morphism of degree \(M\) to a projective line
over the algebraic closure is the projection up to a target automorphism.
\end{proposition}
\begin{proof}
This is \cite[Theorem~3.1]{F3}. Its hypotheses are precisely
distinct signed odd indices, constant nonzero twists and radical
orders at least two. Our identity \eqref{eq:3p} uses its signed
argument \(-\sigma_i u\). After extending to the algebraic closure,
rescaling \(Y_i\) by a root of \(A_i\) removes all constants.
The normalization and map to the line are therefore the ones
in that theorem. The strict inequalities are needed only for the
uniqueness assertion. For example, with two double covers,
\(\varphi(n_i)\ge 8\) gives geometric gonality four. A point of degree one can still occur
in a special fibre. Indeed, choose a nonexceptional rational
\(X_0\) and \(A_i=1/f_{n_i,\sigma_i}(X_0)\). Then the tuple
\(Y_i=1\) for every \(i\) gives a rational point over \(X_0\), where the cover is unramified.
\end{proof}

\subsection{Separating many indices at a bounded-degree point}

Fix a finite list of distinct pairs \((n_i,\sigma_i)\) with
\(n_i\ge11\) odd and \(\sigma_i=\pm1\), and integers \(N_i\ge2\).
For each signed index count the orders still available after
all smaller indices of that sign. Write
\[
 \begin{aligned}
 U_i&=\{d\mid n_i:\ d\nmid n_j
       \text{ whenever }\sigma_j=\sigma_i,\ n_j<n_i\},\\
 \alpha_i&=\frac1{n_i}\sum_{d\in U_i}\varphi(d).
 \end{aligned}
\]
Thus \(\alpha_i\) is the proportion of \(n_i\)-th roots of unity
which are not roots of any of the earlier same-sign equations
\(Z^{n_j}=1\). The identity may be counted when there is no
earlier index. We will discard small orders in any case.
Since \(n_i\in U_i\), we always have
\(\alpha_i\ge\varphi(n_i)/n_i\). The estimate below measures
the support allowed in the twists in terms of this proportion.

Fix \(D\ge1\) and let \(X\) be nonexceptional,
\(K=\mathbb Q(X)\) with \([K:\mathbb Q]\le D\),
\(L=\mathbb Q(u)\), \(H=h(u)\). In particular \(K\subseteq L\)
and \([L:\mathbb Q]\le 2D\). For \(A_j\in K^\times\) put
\[
 \mathcal T_i=\bigcup_{j:\,n_j\le n_i}
   \{v\text{ finite in }L:N_j\nmid \nu_v(A_j)\}.
\]
This definition allows large powers in a twist without charging
primes at which the twist is locally an \(N_j\)-th power up to a unit.

\begin{theorem}\label{thm:3p}
Assume \eqref{eq:fldabc}. Write
\(a_D=((2D+3)!)^{160}\) and \(\gamma_D=1/(2\sqrt{a_D})\).
For all sufficiently large \(\min_i n_i\) in terms of \(D\),
suppose that for each \(i\)
\begin{equation}\label{eq:ferbounds}
 \frac{\mu_L(\mathcal T_i)}{n_i H}
     +\frac{8}{\gamma_D\sqrt{\log\log n_i}}\le \alpha_i.
\end{equation}
Then the algebra over \(K\) defined by
\(Y_i^{N_i}=A_i f_{n_i,\sigma_i}(X)\) is a field of degree
\(\prod_i N_i\). There is no upper bound on the \(N_i\) or on
the number of pairs.
\end{theorem}
\begin{proof}
Order the pairs by increasing index, breaking ties arbitrarily.
Fix row \(i\) and write \(n=n_i\), \(\alpha=\alpha_i\).
Take \(w=-u\) for the plus sign and \(w=u\) for the minus sign.
We shall find an odd prime of \(L\) at which this row has valuation
one modulo \(N_i\) and every earlier row has valuation zero modulo
its own radical degree.

\paragraph{Mass of simple zeros.}
Take \(r+2=\lfloor\gamma_D\sqrt{\log\log n}\rfloor\), so \(r\ge1\)
for large \(n\). The explicit constant in \eqref{eq:fldabc} gives
\[
 \log C_{[L:\mathbb Q],r}\le(\log 2)\,2^{(\log\log n)/4}
 \le(\log n)^{1/4}.
\]
In particular \(C_{[L:\mathbb Q],r}=n^{o(1)}\).
By the bounds proved for Corollary~\ref{cor:fldpower},
\(H\ge\eta_{2D}>0\) and
\(\delta_L\le(2D-1)(2H+\log2)\). Apply
Lemma~\ref{lem:fldone} to \(z=w^n\) and \(F_1(T)=T-1\), with
the identity Belyi map, marked points \(0,1,\infty\) and no
excluded primes. Here \(w^n\ne1\), and the support of \(w^n\)
has mass at most \(2H\). Consequently
\begin{equation}\label{eq:fersimple}
 \sum_{\nu_v(w^n-1)=1}\lambda_v
 \ \ge\ nH\left(1-\frac{2}{r+2}\right)-n^{o(1)}H.
\end{equation}
All estimates with \(o(1)\) in the proof are uniform for fixed \(D\).

\paragraph{Cost of the unwanted orders.}
Use the cyclotomic product
\[
 Q(Z)=\prod_{\substack{d\mid n\\ d\notin U_i}}\Phi_d(Z)
       \ \in\mathbb Z[Z],\qquad \deg Q=n(1-\alpha).
\]
Here \(\Phi_d\) is the monic polynomial of primitive \(d\)-th
roots of unity. The following calculation is the subset estimate
of \cite[Lemma~14.5]{F3}, with the error retained to allow a
decreasing proportion. To see it directly, write
\(\Phi_d(Z)=\prod_{a\mid d}(Z^a-1)^{\mu(d/a)}\) by
M\"obius inversion of \(Z^d-1=\prod_{a\mid d}\Phi_a(Z)\).
On \(|Z|=1+1/n\) the modulus of each \(Z^a-1\) is between
\(1/n\) and \(e+1\). There are at most \(\tau(n)^2\) factors
before cancellation, where \(\tau\) counts divisors. Cauchy's
coefficient bound gives
\[
 \log\|Q\|_1\le\log(n+1)+\tau(n)^2\log((e+1)n)=n^{o(1)}.
\]
Indeed for every \(\epsilon>0\), one has
\(\tau(n)\ll_\epsilon n^\epsilon\), since \(b+1\le p^{\epsilon b}\)
for \(p\ge 2^{1/\epsilon}\), and the ratios
\((b+1)/p^{\epsilon b}\) have finite supremum at each smaller prime.
At a prime where \(w\) has residue order \(d\mid n\) outside
\(U_i\), the reduction of \(\Phi_d(w)\) vanishes. This follows
from the factorization of \(Z^d-1\), as no proper divisor of
\(d\) can give a power of \(w\) congruent to one.
Hence this prime divides \(Q(w)\), which is nonzero because \(w\)
is nontorsion. By \eqref{eq:fldmass} applied to the homogenization
of \(Q\), these primes cost at most
\(n(1-\alpha)H+n^{o(1)}H\) in total.

\paragraph{Removing small residue characteristics.}
We next show that the mass from \eqref{eq:fersimple} in residue
characteristics \(\ell\le n\) or with order \(k\le\sqrt n\)
is at most \(n^{1/2+o(1)}H\).
The residue order \(k\) of \(w\) divides \(n\). If \(k\le\sqrt n\),
the prime divides \(w^k-1\), so these orders cost at most
\(\tau(n)(\sqrt n H+\log2)\) in total. If \(k>\sqrt n\),
then \(\ell^f\equiv1\bmod k\) for some residue degree
\(1\le f\le 2D\). For a fixed \(f\) there are at most
\(f^{2\omega(k)}\) such residue classes modulo \(k\), where
\(\omega(k)\) counts the distinct prime divisors. Indeed at each
odd prime power \(p^a\parallel k\) there are at most \(f\)
classes modulo \(p\). Two lifts \(x,y\) of one class satisfying
the congruence have
\(v_p(x^f-y^f)=v_p(x-y)+v_p(f)\) for distinct positive
representatives. To see this, an exponent prime to \(p\) preserves
the valuation of the difference by the geometric sum, and each
raising to \(p\) adds one by the binomial expansion for odd \(p\).
Thus each class has at most \(p^{v_p(f)}\le f\) lifts modulo \(p^a\).
The Chinese remainder theorem proves the count.
Since \(f^{2\omega(k)}\le\tau(n)^{2\log_2(2D)}=n^{o(1)}\), summing
over \(k\mid n\) and \(f\) bounds the number of possible \(\ell\le n\)
by \(n^{o(1)}(1+\sqrt n)\). All primes above one such \(\ell\)
have total mass at most \(\log n\) by the local degree formula.
The lower bound for \(H\) proves the asserted estimate.

\paragraph{The triangular valuation matrix.}
Subtracting these costs and the twist mass leaves at least
\[
 \begin{aligned}
 &nH\left(\alpha-\frac{2}{r+2}\right)-\mu_L(\mathcal T_i)
       -n^{1/2+o(1)}H\\
 &\hspace{2em}\ge \frac{4nH}{\gamma_D\sqrt{\log\log n}}
       -n^{1/2+o(1)}H>0 ,
 \end{aligned}
\]
by \eqref{eq:ferbounds} and
\(r+2\ge\gamma_D\sqrt{\log\log n}/2\) for large \(n\).
Choose a remaining prime \(v_i\). Its residue order \(k>\sqrt n\)
is odd and divides no earlier index of the same sign. The opposite
argument has order \(2k\), so it cannot contribute to any odd
index. In particular \(u-1\) and \(w-1\) are units. The residue
characteristic exceeds \(n\), hence every earlier \(c_{n_j,\sigma_j}\)
and \(c_{n,\sigma_i}\) is a unit. By \eqref{eq:3p}, writing
\(B_j=A_j f_{n_j,\sigma_j}(X)\), we have
\[
 \nu_{v_i}(B_i)\equiv 1\pmod{N_i},\qquad
 \nu_{v_i}(B_j)\equiv 0\pmod{N_j}\quad(j<i).
\]

For clarity, apply the cyclotomic descent in the proof of
Theorem~\ref{thm:fldrad} over \(L\) with these odd primes.
For a prime \(p\mid M=\prod_jN_j\) put \(h_j=v_p(N_j)\),
\(h=\max_j h_j\). By \eqref{eq:fldcyclo}, any character
\((b_j\bmod p^{h_j})_j\) annihilating the group of the extension
generated by the \(p^{h_j}\)-th roots of \(B_j\) over \(L(\mu_{p^h})\)
satisfies \(\sum_j b_j\nu_{v_i}(B_j)/p^{h_j}\in\mathbb Z\) for every \(i\).
The last row forces \(p^{h_i}\mid b_i\) at the last index.
Descending through the rows, all later terms are now integral
and all earlier terms are integral by the displayed congruences.
Thus every character in the annihilator is trivial. As in that
theorem the solution degree over \(L\) is divisible by
\(p^{\sum_jh_j}\) for every \(p\mid M\), so the algebra over
\(L\) is a field of degree \(M\). The algebra over \(K\) has
dimension \(M\) and embeds into its scalar extension to \(L\).
It is a finite-dimensional domain over \(K\), hence a field.
\end{proof}

One may bound \(\alpha_i\) without listing the divisors.
Choose a set \(P_i\) of primes dividing \(n_i\) such that for each
earlier same-sign index \(n_j<n_i\) some \(q\in P_i\) divides
\(n_i/\gcd(n_i,n_j)\). Every order retaining the full prime powers
of \(n_i\) at all \(q\in P_i\) lies in \(U_i\). The proportion of
such roots is exactly
\[
 1/\Lambda_i=\prod_{q\in P_i}(1-1/q)
\]
by the Chinese remainder theorem applied to the exponent of a
fixed primitive root. In particular \(\alpha_i\ge1/\Lambda_i\).
Thus \eqref{eq:ferbounds} holds eventually if
\(\Lambda_i\le B(\log\log n_i)^\theta\) with fixed \(B\ge1\),
\(0\le\theta<1/2\), and the twists have uniformly bounded
individual support mass modulo their orders. Indeed if that mass
in \(K\) is at most \(R\), each offending prime lies over a
rational prime at most \(\exp(DR)\), and no new rational prime
can become offending after extension to \(L\). This bounds the
mass of their union independently of the length of the list.

In particular bounded length suffices, by choosing one separator
per earlier index of the same sign. A positive uniform lower
bound on \(\varphi(n_i)/n_i\) also suffices, even for unbounded
\(\omega(n_i)\). Compare \cite[Theorems~15.1 and 14.8]{F3}.
The present support bound permits varying proportions and
arbitrary radical orders. Both the length and the reciprocal
totient ratios may be unbounded. For example take indices \(bq_i\)
for a common odd \(b\) and distinct odd primes \(q_i\nmid b\).
One can use \(P_i=\{q_i\}\) and \(\Lambda_i\le3/2\), independently
of the number of primes in \(b\) and of the length of the list.
For just the two signs at one index, rational twists with
\(\log T_{N_i}(A_i)=o(n)\) suffice, since the union mass is bounded
by the sum of these two logarithms.

For fixed orders and rational twists satisfying the bounds
uniformly, one can take \(D=M-1\) and then take the indices
sufficiently large. Any point of absolute degree below \(M\)
has abscissa of degree below \(M\). Over nonexceptional abscissas
the equations are finite \'etale, so normalization leaves these
fibres unchanged, and Theorem~\ref{thm:3p} excludes such points.
Only finitely many exceptional abscissas remain, since the order
\(j\) of the relevant root of unity satisfies \(\varphi(j)\le2D\).
Indeed each prime power \(p^a\mid j\) contributes a divisor
\(p^{a-1}(p-1)\) of \(\varphi(j)\), bounding both \(p\) and \(a\).

\subsection{Rational fibres and the finite-index question}

The exceptional rational abscissas are
\(0,\infty,-3/4,-1,-3/2,-3\), since a rational trace of a root
of unity is an integer in \([-2,2]\), and all five integers occur.
Trace two gives infinity. To evaluate the finite fibres, put
\(E_0(S)=1,\ E_1(S)=1+S\) and
\(E_j(S)=S E_{j-1}(S)-E_{j-2}(S)\) for \(j\ge2\).
Multiplying the symmetric Laurent sum
\(\sum_{l=-j}^j v^l\) by \(v+v^{-1}\) gives the sum of its two
neighbours, hence \(E_{d_n}(v+v^{-1})=v^{-d_n}G_n(v)\).
At nonzero \(X\) use \eqref{eq:3p} with \(s=2+3/X\) to get
\[
 f_{n,+}(X)=(-X)^{d_n}E_{d_n}(-s),\qquad
 f_{n,-}(X)=X^{d_n}E_{d_n}(s)/n.
\]
Writing \(d=d_n\) and \(e_j=\sin(n\pi/j)/\sin(\pi/j)\) for
\(j=3,4,6\), evaluation at \(v=\exp(2\pi i/j)\) gives
\(E_d(v+v^{-1})=e_j\) by summing the geometric progression.
At \(v=1,-1\) the respective values are \(n,(-1)^d\).
This gives the table of \cite[\S2]{F3}, with the row at zero
read from the constant coefficient.
\[
\begin{array}{c|cc}
 X & f_{n,+}(X)& f_{n,-}(X)\\ \hline
 0 &3^d&3^d/n\\
 -3/4 &(3/4)^d n&(3/4)^d/n\\
 -1 &e_6&(-1)^d e_3/n\\
 -3/2 &(3/2)^d e_4&(-3/2)^d e_4/n\\
 -3 &3^d e_3&(-3)^d e_6/n
\end{array}
\]
For a single quadratic twist multiply the entries by its coefficient
and take the rational square roots, counting a zero once. At infinity
the order is \(-d\) and the leading unit is the twist coefficient.
There is one rational point for odd \(d\), while for even \(d\)
there are two or zero according as that coefficient is square or
nonsquare. For simultaneous covers one uses the local orbit rule
of Section~\ref{sec:fldrad} at branch values, including infinity.

For primes \(p\ge11\) all \(e_j\) are \(\pm1\).
An odd \(p\)-valuation eliminates the minus column and the plus
entry at \(-3/4\). In the remaining plus entries, the sign of
\(e_6\) is positive for \(p\equiv1,5\bmod12\), that of \(e_4\)
for \(p\equiv1,3\bmod8\), and that of \(e_3\) for \(p\equiv1\bmod6\).
Requiring even \(d\) wherever a power of three occurs, the
untwisted plus curve therefore has exceptional affine points at
\(0,-1\) for \(p\equiv1\bmod4\), at \(-3/2\) for
\(p\equiv1\bmod8\), and at \(-3\) for \(p\equiv1\bmod12\).
The conditions are cumulative.

These asymptotic results give no usable small threshold.
The companion manuscript \cite[Theorems~7.1 and 8.1]{F3}
reports a different route using its spectral comparison (5.3)
at \(T=8/3\), the first-order rules, the bound
\(K_+(8/3)/2<-0.421\) and finite sieves. Under those inputs
it restricts the two untwisted curves to exceptional abscissas
for every odd \(n\ge51\) and for \(43,47\). It gives the same
restriction for every signed squarefree twist dividing \(6n\)
when \(n\ge53\) is odd. To isolate the exact additional arithmetic
input for simultaneous specialization, let \(X=x_1/x_2\) be a
nonexceptional rational number in lowest terms. Write
\(2+3/X=a/b\) in lowest terms with \(b>0\), and put
\[
 R_{n,\pm}(a,b)=\prod_{j=1}^{d_n}(a\pm b r_j)\in\mathbb Z,\qquad
 f_{n,\pm}(X)=\frac{3^{d_n}R_{n,\pm}(a,b)}
                   {c_{n,\pm}(a-2b)^{d_n}} .
\]
Integrality follows from Galois invariance of a product of
algebraic integers. The identity follows by substituting
\(X=3b/(a-2b)\).

\begin{corollary}\label{cor:ferwitness}
Take distinct signed primes \((p_i,\sigma_i)\) with \(p_i\ge53\).
Assume for each pair the odd-valuation conclusion of
\cite[Theorem~8.1]{F3} at \(X\), namely that some prime
\(\ell\nmid 6p_i\) has odd valuation in
\(R_{p_i,\sigma_i}(a,b)\). If \(A_i\in\mathbb Q^\times\) is supported
on primes dividing \(6p_i x_1x_2\), then for arbitrary \(h_i\ge1\)
the equations \(Y_i^{2^{h_i}}=A_i f_{p_i,\sigma_i}(X)\) give a field
of degree \(2^{\sum_i h_i}\) over \(\mathbb Q\).
\end{corollary}
\begin{proof}
We derive the assertion of \cite[Corollary~8.2]{F3} directly
from the witnesses by the following character argument.
Order the pairs by nondecreasing prime. For row \(i\) put
\(p=p_i\), \(\ell=\ell_i\) its witness. Reduction modulo \(b\)
gives \(R_{p,\pm}\equiv a^{d_p}\), and modulo \(a-2b\) gives
\(R_{p,\pm}\equiv c_{p,\pm} b^{d_p}\). Thus \(\ell\nmid b(a-2b)\)
and \(\ell\nmid x_1x_2\). Reducing \(u^2-(a/b)u+1=0\) in
\(\mathbb F_{\ell^2}\), the selected argument has order \(p\)
by \eqref{eq:3p} and \(G_p(1)=p\not\equiv0\bmod\ell\).
Frobenius fixes or inverts it, so \(\ell\equiv\pm1\bmod p\).
Oddness gives \(\ell\ge2p-1>p\). All twists through row \(i\)
are units. The opposite argument has order \(2p\), so earlier
rows are units, including one of opposite sign at the same prime.
Consequently the rational values \(B_j=A_j f_{p_j,\sigma_j}(X)\)
satisfy
\[
 \nu_{\ell_i}(B_i)\equiv1\bmod 2,\qquad
 \nu_{\ell_i}(B_j)=0\quad(j<i).
\]
Apply \eqref{eq:fldcyclo} over \(\mathbb Q\) with \(p=2\).
An annihilating character gives the integrality conditions
\(\sum_j b_j\nu_{\ell_i}(B_j)/2^{h_j}\in\mathbb Z\).
Starting with the last row, each diagonal coefficient is a unit
modulo \(2^{h_i}\), forcing \(2^{h_i}\mid b_i\) by descending
induction. The degree argument of Theorem~\ref{thm:fldrad} gives
full degree. This use of odd valuations requires no height bound.
\end{proof}

Finally, the recurrence gives \(2^{11}E_{11}(-1/2)=2209=47^2\).
Thus \(C_{23,+}\) has the nonexceptional points \((-2,\pm47)\).
They cannot meet the extra square condition \(3+4X\) in the
descent since its value is \(-5\). This distinction also matters
at \(p=31\). The separate finite descent cited in \cite[\S16]{F3}
reports only the point at infinity on each \(C_{31,\pm}\).
That case concerns \(3p=93\). Neither this application nor
Theorem~\ref{thm:3p} determines the comparison Selmer groups
for the equation with unrestricted base and exponent \(31\).

For context, the finite descent in \cite[Theorems~12.2, 13.1
and \S16]{F3} reports both signs at \(132\) earlier primes and at
\(683,883,967,1051,1171,1471\), and the plus sign alone at
\(991,1543\). Its total is therefore \(138\) pairs and \(278\)
individual curves, subject to the cited descent lemmas and
certificates. In the range \(13\le p\le2000\), adjoining the
spectral conclusion for \(p\ge43\) leaves \(13,17,29,37,41\)
outside the combined determination, giving \(293\) of \(298\)
pairs. These counts describe the scope of the companion results.
Neither the finite certificates nor the spectral comparison
are premises of our asymptotic specialization theorems.

\subsection{All odd indices under a uniform height inequality}
The prime estimate for this application has a stronger moving-degree
counterpart in the author's earlier series
\cite[Hypothesis~10.2 and Theorem~10.3]{RIII}, with branch
parameter one. The related triangular independence criterion is
in \cite[Theorem~7.4 and Corollaries~7.5--7.6]{RVII}. For odd
\(n>1\), the identity \(\Phi_n(-T)=\Phi_{2n}(T)\) for the
cyclotomic polynomials follows by negating primitive roots.
The two signs therefore correspond to orders \(n\) and \(2n\)
in the parameter \(u\). Here we allow twists whose valuations
are constrained only modulo the individual radical orders and
compute the full degree over the field of the abscissa. We give
a direct fixed-degree argument to isolate the precise height
input. Corollary~\ref{cor:growing} below uses the stronger
prime estimate separately.

There is a second way to handle the many divisors of \(n\).
We adapt the cyclotomic splitting in
\cite[Lemma~3.1 and Proposition~3.4]{Stew} from real Lehmer pairs
to arbitrary algebraic numbers of bounded degree. We need a height
bound in growing fields. The specific hypothesis here is a consequence
of the third conjunct of \cite[lines 68--79]{AAC}. For every integer \(t\ge1\)
there are positive constants \(U_t,V_t\) such that in every number
field \(E\) of degree \(e\), for all \(z\in E\setminus\{0,1\}\),
\begin{equation}\label{eq:feruniform}
 h(z)\le\left(1+\frac1{t+1}\right)R_E(z)+
 U_t\left(\delta_E+(1+\log e)^{V_t}\right).
\end{equation}
Only the existence of the constants is required. In particular,
the argument below uses \eqref{eq:feruniform} separately from
\eqref{eq:fldabc}.

\begin{theorem}\label{thm:ferall}
Assume \eqref{eq:feruniform}. Fix \(D\ge1\) and \(0<\epsilon<1\).
Use the signed pairs, \(X,K,L,H,N_i,A_i,\mathcal T_i\) of
Theorem~\ref{thm:3p}, with \(X\) nonexceptional and
\([K:\mathbb Q]\le D\). For any finite list of distinct signed
odd indices sufficiently large in terms of \(D,\epsilon\),
the fibre algebra over \(K\) is a field of degree \(\prod_i N_i\)
provided
\[
 \mu_L(\mathcal T_i)\le(1-\epsilon)\varphi(n_i)H
 \qquad\text{for every }i.
\]
There is no separation requirement. In particular the conclusion
holds with uniformly bounded individual twist support mass as
\(\min_i n_i\to\infty\), for arbitrary radical orders.
\end{theorem}
\begin{proof}
For \(w=\pm u\) we show that the mass in \(L\) of primes \(v\)
of residue characteristic larger than \(n\) with
\[
 \operatorname{ord}_{(\mathcal O_L/v)^\times}(\overline w)=n,
 \qquad \nu_v(w^n-1)=1
\]
is at least \((1-o(1))\varphi(n)H\), uniformly for \([L:\mathbb Q]\le2D\).
Here \(w\) must be a unit for its residue order to be defined.
As in the proof of Theorem~\ref{thm:3p}, the height lower bound
and discriminant estimate for \(L=\mathbb Q(w)\) are elementary.

Put \(y=(\log n)/16\), \(r=\prod_{q\mid n,\,q\le y}q\) over primes
and \(k=n/r\). Then \(r\le n^{1/4}\) for large \(n\).
Indeed the primes in \((m,2m]\) divide \(\binom{2m}{m}\le4^m\)
collectively. Summing over dyadic intervals up to the first power
of two at least \(y\) gives \(\sum_{q\le y}\log q\le2y\log4\).
Further,
\[
 \sum_{q\mid n,\,q>y}\frac1q\le
 \frac{\log n}{y\log y}=o(1),
 \qquad k\varphi(r)=(1+o(1))\varphi(n).
\]
The second formula follows by taking logarithms of the product
of \((1-1/q)^{-1}\) over the omitted primes.

Set \(E=L(\mu_r)\), so \(e=[E:\mathbb Q]\le2Dr\).
We have \(\delta_E\le\delta_L+r\log r\). Indeed the minimal
polynomial of a primitive \(r\)-th root over \(L\) is a monic
factor of \(Z^r-1\) over \(\mathcal O_L\), and its discriminant
divides that of \(Z^r-1\) by the discriminant product formula.
The relative field discriminant divides the polynomial discriminant,
which proves the estimate by taking norms and using the tower
formula. These arguments include \(r=1\).

For each primitive \(r\)-th root \(\xi\) put \(z=w^k/\xi\).
Then \(h(z)=kH\) and \(\sigma_E(z)=\sigma_E(w)\le2H\).
For fixed \(t\), the error term in \eqref{eq:feruniform} is
\(o(kH)\) uniformly, since \(k\ge n^{3/4}\),
\(\delta_L=O_D(H)\), \(H\ge\eta_{2D}\) and
\((1+\log e)^{V_t}=O_{D,t}((\log n)^{V_t})\).
In detail, after division by \(kH\) the error is bounded by
\[
 O_{D,t}\left(
 n^{-3/4}+\frac{\log n}{n^{1/2}}+
 \frac{(\log n)^{V_t}}{n^{3/4}}\right).
\]
Each term tends to zero for fixed \(t\). This order of taking the
limits is essential because the exponent \(V_t\) depends on \(t\).
The mass of primes where \(z-1\) has positive valuation is
\(R_E(z)-\sigma_E(z)\). With multiplicities their mass is at most
\(h(z-1)\le kH+\log2\). Twice the former mass minus the latter
is a lower bound for the mass where that valuation is one. Thus for each
\(\xi\) we obtain at least
\[
 \left(1-\frac{2}{t+2}-o(1)\right)kH
\]
of simple zeros of \(w^k-\xi\). Remove primes above \(n\), at
cost at most \(\log n\). The remaining sets for distinct \(\xi\)
are disjoint because \(Z^r-1\) has distinct roots in these residue
fields. Every such zero is simple for \(w^n-1\) as well, by factoring
\((w^k)^r-1\).

For a surviving prime the order of \(\overline w^k\) is \(r\).
If the order of \(\overline w\) is a proper divisor of \(n\),
it divides \(n/q\) for some prime \(q\mid n\).
No \(q\mid r\) is possible, since otherwise
\((\overline w^k)^{r/q}=1\). For \(q>y\) the element
\(\overline w^{k/q}\) then belongs to \(\mu_r\) in the residue
field. Its \(q\)-th power is \(\overline\xi\), so it equals
\(\overline{\xi}^{\,b_q}\) for \(qb_q\equiv1\bmod r\), taking
\(b_q=1\) if \(r=1\). For this \(\xi\) the cost of removal is at most
\[
 \sum_{q\mid n,\,q>y} h(w^{k/q}/\xi^{b_q}-1)
 \ \le\ \sum_{q\mid n,\,q>y}((k/q)H+\log2)=o(kH).
\]
Summing over \(\xi\) gives mass at least
\((1-2/(t+2)-o(1))\varphi(n)H\) in \(E\).

For a surviving prime \(P\mid v\) of \(E/L\), the embedding
of residue fields preserves the order of \(\overline w\).
Also \(1=\nu_P(w^n-1)=e(P/v)\nu_v(w^n-1)\), so the valuation
downstairs is one. Distinct primes upstairs may restrict to the
same prime. This causes no loss of the lower bound since
\[
 \sum_{P\mid v}\lambda_P=
  \lambda_v\frac{\sum_{P\mid v} f(P/v)}{[E:L]}
  \le \lambda_v.
\] For primes of \(L\) in residue characteristic
at most \(n\) the elementary residue-class count in the proof of
Theorem~\ref{thm:3p} costs at most \(n^{1/2+o(1)}H\).
This is \(o(\varphi(n)H)\), since \(n/\varphi(n)\le\tau(n)\).
First let \(n\) grow and then take \(t\) arbitrarily large to obtain
the desired lower bound.

At each index \(n_i\), remove the primes in \(\mathcal T_i\).
The strict margin \(\epsilon\) leaves a prime of exact order
\(n_i\) for the chosen sign. The opposite argument has order
\(2n_i\). Thus all earlier indices give units before twisting.
The triangular valuation argument at the end of the proof of
Theorem~\ref{thm:3p} applies verbatim. That algebraic argument
uses neither height hypothesis. Finally the bounded individual
support assumption bounds the union mass independently of the
list, as explained after Theorem~\ref{thm:3p}, while
\(\varphi(n_i)H\) grows uniformly.
\end{proof}

In particular, after fixing a common bound for the individual
support masses, the entire tail of the signed square classes at
each nonexceptional \(X\) is linearly independent over
\(\mathbb F_2\) in \(K^\times/K^{\times2}\). Indeed any relation
would involve a finite sublist and prevent its quadratic equations
from yielding the product degree. This conclusion still does not
supply a usable threshold for a specified small prime.

\subsection{Growing abscissa degree and the scalar in the twist}
For growing fields the earlier argument removing all residue
characteristics up to \(n\) is unavailable. Formula \eqref{eq:3p}
shows exactly which extra scalar can obstruct the triangular test.
Include it in the twist by putting
\[
 A'_j=A_j/c_{n_j,\sigma_j},\qquad
 \mathcal U_i=\bigcup_{j:\,n_j\le n_i}
   \{v\text{ finite in }L:N_j\nmid\nu_v(A'_j)\}.
\]
For \(w=\pm u\) let \(\mathcal P_n(w)\) consist of the primes of
\(L=\mathbb Q(w)\) where \(w\) is a unit of residue order \(n\)
and \(\nu_v(w^n-1)=1\). Fix \(0<\alpha<1\). The precise additional
input from \cite[Theorem~10.3]{RIII} with branch parameter one is
\begin{equation}\label{eq:growing}
 \mu_L(\mathcal P_n(w))=(1+o_\alpha(1))\varphi(n)h(w)
 \quad\text{uniformly if}\quad
 [L:\mathbb Q]\le n\exp(-(\log n)^\alpha).
\end{equation}
We assume this estimate here, including its uniformity in \(w\).
It applies to either sign without adjoining any new roots of unity.

\begin{corollary}\label{cor:growing}
Assume \eqref{eq:growing}. With \(0<\epsilon<1\) fixed, retain
the data of Theorem~\ref{thm:ferall}, replacing the fixed degree
bound and the bound on \(\mathcal T_i\) by
\[
 [L:\mathbb Q]\le n_i\exp(-(\log n_i)^\alpha),\qquad
 \mu_L(\mathcal U_i)\le(1-\epsilon)\varphi(n_i)H
 \quad\text{for every }i.
\]
For \(\min_i n_i\) sufficiently large in terms only of
\(\alpha,\epsilon\), the fibre algebra over \(K\) is again a field
of degree \(\prod_i N_i\).
\end{corollary}
\begin{proof}
Write \(d=[L:\mathbb Q]\). Dobrowolski's lower bound \cite{Dob}
gives \(H\gg1/(d\log^3(2d))\), using Northcott \cite{Northcott}
in the finitely many small degrees. If \(p_1<\cdots<p_s\) are the
prime divisors of \(n\), then \(p_j\ge j+1\), so
\(n/\varphi(n)\le\prod_{j=1}^s(j+1)/j=s+1\le1+\log_2 n\).
Consequently the displayed degree restriction gives
\[
 \varphi(n)H\gg\frac{\exp((\log n)^\alpha)}{\log^4(2n)}
 \longrightarrow\infty .
\]
For row \(i\), put \(n=n_i\), \(w=-\sigma_i u\).
The primes over \(6\) have mass at most \(\log 6\). Removing
them and \(\mathcal U_i\) from \(\mathcal P_n(w)\) leaves mass
at least \((\epsilon+o_\alpha(1))\varphi(n)H-\log 6>0\).
Choose one remaining prime. The two arguments \(w,-w\) have
orders \(n,2n\), so \(u-1\) and both geometric-sum denominators
are units. Every earlier sum is a unit, including one at the same
index of opposite sign. The current sum has valuation one. Now
\[
 A_j f_{n_j,\sigma_j}(X)=
 A'_j\,3^{d_{n_j}}(u-1)^{1-n_j}G_{n_j}(-\sigma_j u).
\]
Each \(A'_j\) through the current row has valuation divisible
by \(N_j\). This gives exactly the two congruences in the
triangular step of Theorem~\ref{thm:3p}. That step only requires
odd residue characteristic, with no field degree restriction.
Applying it gives the asserted degree over \(L\) and then over
\(K\) by descent of the domain property.
\end{proof}

\section{Signed trinomials at every sufficiently large exponent}\label{sec:tri}

We prove Theorem~\ref{main:tri}. The use of low-genus quotients
to control specialization with symmetric monodromy is classical
in this problem. See in particular Monderer and Neftin \cite{MN}.
Here a direct count gives the genera needed for each degree in
our range, leaving exactly the root obstruction over a fixed
number field. We first settle that obstruction over the rationals.

\subsection{Rational points on the normalized power pullback}
Fix signs \(\epsilon,\eta\) and integers \(d>e\ge1\),
putting \(r=d-e\). Consider the smooth completion of
\[
                 x^n=\eta z^e(z^r-\epsilon).
\]
A simple zero at a root of \(z^r=\epsilon\) implies geometric
irreducibility by Eisenstein in the corresponding local ring.

\begin{proposition}\label{prop:triroot}
If \(m=n/\gcd(n,de)\ge3\), the full rational point set consists
of one branch at each rational solution of \(z^r=\epsilon\)
and the following two sets of branches, indexed by rational \(u\):
\[
 \begin{array}{c|c}
 z=0 & u^{\gcd(n,e)}=-\eta\epsilon\\
 z=\infty & u^{\gcd(n,d)}=\eta .
 \end{array}
\]
\end{proposition}
\begin{proof}
Suppose \(x,z\) are finite and \(x\ne0\). Write \(z=A/B\) in
lowest terms with \(B>0\), and \(C=A^r-\epsilon B^r\).
Then
\[
 x^n=\frac{\eta A^e C}{B^d},\qquad
 \gcd(A,B)=\gcd(A,C)=\gcd(B,C)=1 .
\]
At primes dividing \(A,B,C\) respectively the valuations show that
\(|A|,B,|C|\) are powers of respective orders
\(n/\gcd(n,e),n/\gcd(n,d),n\). All are \(m\)-th powers.
The identity \(A^r-\epsilon B^r=C\) therefore gives, after moving
terms of opposite signs, a sum of two positive \(m\)-th powers
equal to a third. Fermat's last theorem \cite{Ribet,Wiles,TW}
excludes this. The remaining points lie over zeros and poles.
Lemma~\ref{lem:local} applied with parameters \(z\) and \(1/z\)
gives the indicated leading units and the branch counts.
\end{proof}

\subsection{The geometric group and its quotients}
Reimpose \(r\ge5\) and \(\gcd(d,e)=1\) as in
Theorem~\ref{main:tri}. Set \(\pi(z)=\eta z^e(z^r-\epsilon)\). Its derivative is
\(\eta z^{e-1}(dz^r-\epsilon e)\). Since \(\gcd(r,e)=1\),
the nonzero critical points are simple and give \(r\) distinct values
\[
             t^r=\eta^r(-1)^r\epsilon^d\, r^r e^e/d^d .
\]
They give transpositions in the sheet action. The normal subgroup
generated by these transpositions acts transitively. Otherwise
its orbits give an intermediate cover of degree greater than one
branched only at zero and infinity. By Riemann--Hurwitz such a
cover is totally ramified at zero, impossible because \(\pi\)
has a simple zero. A transitive group generated by transpositions
is symmetric, since the edges of a connected graph generate
all transpositions by conjugating along paths. Thus both geometric
and arithmetic groups are \(S_d\).

\begin{lemma}\label{lem:trigenus}
Every proper subgroup \(H<S_d\) without a common fixed letter
is contained in a subgroup whose quotient of the Galois closure
has genus at least two.
\end{lemma}
\begin{proof}
For a subgroup under consideration write \(q\) for its index,
\(a\) for the number of two-cycles induced by a transposition on
the cosets, and \(c_j\) for the number of orbits of a \(j\)-cycle
there, with \(c_1=q\). At zero and infinity the permutations on
letters have a single cycle of lengths \(e\) and \(d\), respectively,
with the other letters fixed. Hence the quotient genus satisfies
\begin{equation}\label{eq:trigenus}
                   2g-2=r a-c_e-c_d .
\end{equation}

\paragraph{Primitive action on letters.}
If \(H\) is primitive it contains no transposition. Otherwise the
graph of its transpositions has a nontrivial component and an
\(H\)-invariant partition into components, so must be connected,
forcing \(H=S_d\). Thus \(a=q/2\), and \(r\ge5\) makes
\eqref{eq:trigenus} positive since \(c_e+c_d\le2q\).

\paragraph{Transitive imprimitive action.}
Enlarge \(H\) to the stabilizer of a partition into equal blocks
of size \(b\), \(2\le b\le d/2\). The cosets are these partitions,
so \(q\ge\binom{d-1}{b-1}\ge d-1\) by choosing the block through
one letter. A transposition fixes a partition exactly when both
letters are in the same block. Therefore
\[
 a=\frac{q(d-b)}{2(d-1)},\qquad c_d\le(q+1)/2 .
\]
Indeed a full cycle fixes exactly one such partition, into cosets
of the unique subgroup of size \(b\) in a cyclic group of order \(d\).
For \(e\ge2\) a fixed partition for an \(e\)-cycle must contain its
support in one block. If any block moves, all its letters move and
the union of the moving blocks is precisely the support by transitivity
on that support, giving \(b\mid e\), contrary to \(\gcd(e,d)=1\).
The fraction fixed is thus at most \((b-1)/(d-1)<1/2\).
Consequently \(c_e\le3q/4\) and
\(ra\ge5qd/(4(d-1))>5q/4+1/2\).

If \(e=1\), then \(ra=q(d-b)/2>3q/2+1/2\) for \(d-b\ge4\).
The remaining case is \(d=6,b=3\), where \(q=10,a=3\).
The powers of a six-cycle fix \(10,1,1,4,1,1\) partitions
in order. The order-three powers must preserve the two blocks,
giving their two cycles. The involution must exchange the blocks,
giving \(2^3/2=4\) choices. Thus \(c_6=18/6=3\) by orbit counting,
and \(2g-2=15-10-3=2\).

\paragraph{Intransitive action.}
A smallest orbit has size \(2\le k\le d/2\). Enlarge \(H\) to
the stabilizer of a \(k\)-subset. Then \(q=\binom dk\) and
\(a=\binom{d-2}{k-1}\) by counting subsets containing exactly
one of the two exchanged letters. We have
\[
 c_e\le\binom rk+qk/d,\qquad c_d<qk/d .
\]
Indeed a subset meeting the support of an \(e\)-cycle in \(j>0\)
letters has stabilizer of order at most \(j\) in the cyclic group,
as the group acts freely on its support. Summing reciprocal orbit
lengths gives the first bound, since the average intersection
size is \(ke/d\). For the full cycle the same bound is strict:
a set of \(k\) consecutive letters has trivial stabilizer and
\(k>1\).

It suffices to prove
\[
 r\binom{d-2}{k-1}-2\binom{d-1}{k-1}-\binom rk\ge0.
\]
The expression is discretely concave in \(r\) by Pascal's identity,
so test \(r=d-1\) and \(r=5\). At the former endpoint multiplication
by \(d/q\) gives \((k-1)d-k(k+1)\ge0\), using \(d\ge\max(6,2k)\).
At the latter endpoint multiply by \(d(d-1)/q\). We need
\[
 k(3d+2-5k)\ \ge\ \binom5k d(d-1)/\binom dk .
\]
For \(k\ge6\) the right side vanishes. For \(k=2,3,4,5\)
it is nonincreasing in \(d\), being \(20,60/(d-2),
120/((d-2)(d-3)),120/((d-2)(d-3)(d-4))\), respectively.
At the minimal \(d=6,6,8,10\) the left sides are
\(20,15,24,35\), respectively, and suffice. Strictness of the
bound on \(c_d\) now finishes the proof.
\end{proof}

\subsection{Simultaneous specialization}
\begin{proof}[Proof of Theorem~\ref{main:tri}]
For unequal pairs \((d,e)\) the nonzero critical values lie on
distinct circles. Indeed their modulus is
\((1-u)u^{u/(1-u)}\) for \(u=e/d\). Its logarithmic derivative
in \(u\) is \(\log(u)/(1-u)^2<0\), and \(u\) is reduced.
For equal pairs the sign hypothesis separates the critical values.
Thus open inertia in the joint splitting field at these values
acts in just one factor. Its conjugates generate that whole factor,
by the individual monodromy calculation. The geometric group,
and hence the arithmetic group, is the direct product.

Fix \(K\). For each factor a proper specialization with no root
over \(K\) yields a \(K\)-point on one of the finitely many quotients
in Lemma~\ref{lem:trigenus}. By Faltings \cite{Faltings} these
points give only finitely many values \(t\in K\).
Suppose next that all projections are full but the joint subgroup
is proper. Then a nonempty product of signs is trivial on it.
To see this, argue by induction on the number of factors. If
the projection onto all but the last is proper, use induction.
Otherwise the kernel of that projection maps to a proper normal
subgroup of the final \(S_d\). Every such subgroup lies in \(A_d\):
its intersection with \(A_d\) is trivial or \(A_d\) by simplicity,
and in the former case it centralizes \(A_d\), whose centralizer
is trivial since commuting with all three-cycles preserves every
three-element support. Hence the last sign factors through the
previous product, where every homomorphism to the group of order
two is a product of signs, as transpositions are conjugate and
generate each factor.

The double cover for that character ramifies at all the nonzero
critical values of each participating factor, hence at least five
points. Riemann--Hurwitz gives genus at least two. Faltings again
leaves finitely many \(t\). Add the branch values to this finite
list. For \(x\in K^\times\) nontorsion, \(h(x^n)=nh(x)\)
exceeds all its heights for large \(n\), uniformly by Northcott.
A root certainly prevents a full projection. This proves the
equivalence over \(K\). For \(K=\mathbb Q\) apply
Proposition~\ref{prop:triroot} in every factor.
\end{proof}

For example \(Z^6-Z-x^n\) and \(Z^7-Z^2-x^n\) give the joint
group \(S_6\times S_7\) for every sufficiently large \(n\) and
all rational \(x\ne0,\pm1\). The rational root exclusions already
hold for \(n>28\). The joint group threshold is ineffective here.
For every fixed number field, Proposition~\ref{prop:expbound}
under \eqref{eq:fldabc} gives an effective threshold for full
specialization, since open inertia generates the full product.

\subsection{An explicit root bound with moving coefficients}

For individual points there is a shorter estimate than the one
through all the Galois quotients. It permits coefficients in the
varying field itself. Neither coprimality nor the lower bound
\(r\ge5\) is needed.

\begin{proposition}\label{prop:trirootfield}
Assume \eqref{eq:fldabc}. Let \(L\) have absolute degree \(j\),
take \(a,b,x,z\in L^\times\), and let
\[
 x^n=a z^e(z^r-b),\qquad n,e,r\ge1,\qquad d=e+r .
\]
Then
\[
\begin{aligned}
 n h(x)&\le h(a)+(1+d/r)h(b)+\log2\\
 &\quad+\frac d r
 \left(\frac32\big(2h(x)+\sigma_L(a)+\sigma_L(b)+\delta_L\big)
                   +C_{j,1}\right).
\end{aligned}
\]
In particular fix \(K\), take \(a,b\in\{\pm1\}\), \(L=K(x)\)
and \(j\le J\) for a fixed \(J\). Choose a primitive generator
\(\alpha\) of \(K/\mathbb Q\), \(T=1+\binom J2\), and put
\[
 W=(J-1)\big(2h(\alpha)+2\log(2T)+\log2\big),\qquad
 M_J=\sum_{i=1}^{J}i\big(2\lceil(2\exp(1))^i\rceil+1\big)^{i+1}.
\]
For nontorsion \(x\) a necessary condition is
\[
 n\le \frac{3dJ}{r}
      +M_J\left(\log2+\frac d r\big(\tfrac32 W+C_{J,1}\big)\right).
\]
\end{proposition}
\begin{proof}
Put \(u=z^r/b\ne1\). At a prime where \(a,b,x\) are units,
positive valuation of \(z\) forces positive valuation of the right
side, and negative valuation gives \(d\nu_v(z)<0\).
Hence \(z\) and \(z^r-b\) are units. This proves
\(R_L(u)\le\sigma_L(a)+\sigma_L(b)+2h(x)\). Apply
\eqref{eq:fldabc} with parameter one, then combine
\(r h(z)\le h(u)+h(b)\) and
\(n h(x)\le h(a)+d h(z)+h(b)+\log2\).

For the last assertion some \(\alpha+i x\), \(1\le i\le T\),
generates \(L\) by separation of embeddings. The discriminant
estimate in Corollary~\ref{cor:fldsmall} yields
\(\delta_L\le2(J-1)h(x)+W\). The coefficient count of
Proposition~\ref{prop:expbound} bounds by \(M_J\) the number
of elements of degree at most \(J\) and height at most one.
The powers \(1,x,\ldots,x^{M_J}\) are distinct, so
\(h(x)>1/M_J\). Substitution gives the claimed bound.
\end{proof}

This gives a finite determination over every fixed \(K\) for
the signed equations when \(n\) exceeds this explicit bound.
For the nonzero finite abscissas enumerate the roots of unity
\(\xi\in K\), factor \(aZ^e(Z^r-b)-\xi^n\) over \(K\), and take
its linear factors. The affine chart is smooth there since the
derivative in \(x\) is nonzero. At zero and infinity use the
branch equations of Proposition~\ref{prop:triroot} over \(K\).
In bounded absolute degree the same procedure uses the finite
list of roots of unity of degree at most \(J\) and factors over
\(K(\xi)\) for the points defined over their abscissa field.
For \(d=2,e=r=1\), writing \(y=2z-b\) gives
\[
                         y^2=b^2+4x^n/a .
\]
This includes hyperelliptic curves of genus
\(\lfloor(n-1)/2\rfloor\), since the right side has \(n\)
simple zeros and a pole of order \(n\). The explicit bound controls the points alone.
Its dependence on \(J\) makes numerical application impractical.

\section{Limitations and open problems}
The density-one argument selects a common set of exponents by
finiteness on a sequence of curves. It need not decide any prescribed
prime exponent, and does not give a numerical threshold for the
good multiples of a fixed integer. Beyond the cases of Theorems~\ref{thm:abelloss} and~\ref{main:tri},
it remains to obtain the general all-large-exponent conclusion over a fixed number field without
the height input when the base has unrestricted support. For variable fields the proof of containment over \(K(x)\)
for arbitrary inertia groups uses a fixed torsion stratum and does not establish that
\(\mathcal B_D\) misses only finitely many multiples of each large
fixed integer. The weaker divisibility on \(\mathcal A_D\) does
have this property.

The height proofs distinguish the cases of rational points and
fields of higher degree. The latter require the discriminant term
in \eqref{eq:fldabc}. The degree bound on the base field alone
cannot replace control of its discriminant. For example, take
\(Y^2=t-1\), \(t=2^n\) and \(L=\mathbb Q(\sqrt{2^n-1})\).
These fields have degree at most two and the fibre splits over
each of them. Geometric inertia at one has order two, yet the
specialized subgroup over \(L\) is trivial. Here \(L\) contains
the chosen root by construction. The example illustrates the
restriction to \(K(x)\) or to fields satisfying a discriminant
bound in the all-large-exponent assertion. For the Fermat models
the removal of the separation condition under the fixed-degree
input alone remains open. Theorem~\ref{thm:ferall} uses the
separate estimate \eqref{eq:feruniform}.

\section{Code and reproducibility}
All arguments for the uniform theorems are symbolic. The degree
map \eqref{eq:fldphi} can be evaluated by clearing the common
denominator of the entries and computing the image of the
resulting matrix modulo that denominator. The exceptional fibres
require only polynomial factorization and finite Galois orbits
as explained in Section~\ref{sec:fldrad}. The examples are derived
in the text. The finite computations cited from the companion
study \cite{F3} are separate from the proofs of the uniform
theorems. No numerical search or machine proof of these theorems
is claimed here.

The finite computations of the series, with their programs,
recorded outputs and instructions, are archived in the
computational companion \cite{CodeV5}, \href{https://doi.org/10.5281/zenodo.25401193}{doi:10.5281/zenodo.25401193}.
Its script \texttt{src/check\_trinomials.py} checks, for
\(6\le d\le150\), the binomial inequality and the genus formula
\eqref{eq:trigenus} used in the proof of Lemma~\ref{lem:trigenus},
with an independent count of orbits by Burnside's lemma. These
finite checks do not replace the proof for arbitrary \(d\).

\section{Provenance statement}
OpenAI ChatGPT and Codex assisted in the mathematical exploration,
comparison of sources, preparation of the proofs and typesetting.
The manuscript incorporates earlier working material of the author
on uniform descent and the Fermat family. The external height
statements used as hypotheses are identified at their points of
use. Anthropic Claude added the citation of the archived code and the explanatory comments in its programs. No independent human verification or formal certification
of this manuscript is asserted.

\renewcommand{\bibliofont}{\small}

\end{document}